\documentclass[11pt,a4paper,twoside]{article}
\usepackage[hmargin=26mm,top=24mm,bottom=21mm,headheight=15pt,headsep=15pt,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,tikz}
\usepackage{microtype,fancyhdr,titlesec}
\usepackage[font=small,labelfont=sc,skip=6pt,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}

\definecolor{ink}{RGB}{32,65,100}
\definecolor{rust}{RGB}{156,64,33}

\hypersetup{
  pdfauthor={Xiaoyu Li},
  pdftitle={Curvature, Retractions, and Local Long-Step Acceleration in Riemannian Gradient Descent},
  pdfsubject={Riemannian Optimization and the Silver Rate},
  bookmarksnumbered=true
}

\titleformat{\section}[block]{\normalfont\large\bfseries}{\thesection.}{.5em}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt minus 3pt}{7pt plus 1pt minus 2pt}
\titleformat{\subsection}[block]{\normalfont\normalsize\bfseries}{\thesubsection.}{.5em}{}
\titlespacing*{\subsection}{0pt}{12pt plus 3pt minus 2pt}{5pt plus 1pt minus 1pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{8.5pt plus 2pt minus 3.5pt}%
  \setlength{\belowdisplayskip}{8.5pt plus 2pt minus 3.5pt}%
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\E}{\mathcal E}
\newcommand{\F}{\mathcal F}
\newcommand{\Hyp}{\mathbb H}
\newcommand{\Sph}{\mathbb S}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\sq}[1]{\lVert #1\rVert^2}
\newcommand{\opnorm}[1]{\lVert #1\rVert_{\mathrm{op}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}
\newcommand{\para}[1]{\par\smallskip\noindent\textit{#1.}\enspace}

\DeclareMathOperator{\grad}{grad}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\Retr}{Retr}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\St}{St}
\DeclareMathOperator{\SPD}{SPD}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\secK}{sec}
\DeclareMathOperator{\skewtri}{skew_{tri}}
\DeclareMathOperator{\qf}{qf}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\inj}{inj}
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\sech}{sech}

\allowdisplaybreaks[1]

\begin{document}
\thispagestyle{plain}
\begingroup
\centering
{\fontsize{17}{21.5}\selectfont\mdseries Curvature, Retractions, and Local Long-Step\\Acceleration in Riemannian Gradient Descent\par}
\vspace{8pt}
{\large Xiaoyu Li\par}
\vspace{2pt}
{\small University of New South Wales\par}
{\small\href{mailto:xiaoyu.li2@unsw.edu.au}{\texttt{xiaoyu.li2@unsw.edu.au}}\par}
\endgroup
\smallskip

\renewenvironment{abstract}{\begin{list}{}{\leftmargin=1.8em\rightmargin=1.8em}\item\relax
\small\noindent\textsc{Abstract.}\enspace}{\end{list}}
\begin{abstract}
Accelerated Riemannian methods typically use vector transport and iterate
memory, whereas practical computations apply memoryless retraction gradient
descent
$x_i=\operatorname{Retr}_{x_{i-1}}(-(h_i/L)\operatorname{grad}f(x_{i-1}))$. We
study how sectional curvature and retraction order govern long-step Silver
schedules ($p=\log_2(1+\sqrt{2})$). First, on Hadamard manifolds of dimension
$d\ge 2$ with sectional curvature at most $-\kappa<0$, every globally
geodesically convex, $L$-smooth function has sharp gradient bound
$L/\sqrt{\kappa}$. Paired with a hyperbolic Lyapunov potential, this gives
curvature-penalty-free $O(L R_0^2/n)$ unit-step convergence on pinched Hadamard
spaces and compresses Silver radial transit on
$(L/\kappa)\ln\cosh(\sqrt{\kappa}d_M(x,x_\star))$ from $\Theta(\sqrt{\kappa}R_0)$
to $\Theta((\sqrt{\kappa}R_0)^{1/p})$ steps. Second, at a minimizer $x_\star$
with isotropic Hessian, the $k$-th Silver block and midpoint maps ($n=2^k-1$,
fixed $k$) admit closed-form Taylor coefficients in $\mathbb{Q}(\sqrt{2})$: for
first-order retractions, second-order aberration yields eigenvalue $2-\sqrt{2}$,
so as $k\to\infty$ the quadratic midpoint and terminal Taylor coefficients scale
as $\Theta(n^{1/2})$ and $\Theta(n^{1/2-p})$; for second-order retractions, the
quadratic jet vanishes and the cubic coefficients scale as $\Theta(n^{3/2-p})$
and $\Theta(n^{3/2-2p})$. On Stiefel manifolds, the Polar retraction is
second-order in the Euclidean metric yet strictly first-order in the canonical
metric. Third, we prove the exact rate of dyadically capped Silver schedules in
Euclidean space, while on manifolds of bounded sectional curvature---via
propagator non-expansiveness and triangle holonomy---we prove a single-block
bound under a smallness condition and local accelerated linear convergence for
restarted Silver blocks under strong geodesic convexity.
\end{abstract}
\begin{list}{}{\leftmargin=1.8em\rightmargin=1.8em\topsep=3pt}\item\relax
\end{list}

\section{Introduction}\label{sec:intro}

In Euclidean space $\R^d$, classical convergence theory for memoryless gradient
descent $x_i = x_{i-1} - (h_i/L)\nabla f(x_{i-1})$ on a convex, $L$-smooth
objective $f\colon\R^d\to\R$ minimized at $x_\star$ restricts normalized step
sizes to the Fej\'er-monotone interval $h_i\in(0,2)$, yielding worst-case
suboptimality $O(L\sq{x_0-x_\star}/n)$~\cite{Nes}. Altschuler and
Parrilo~\cite{AP1,AP2} demonstrated that relaxing step-wise monotonicity unlocks
a strictly faster convergence regime without momentum or auxiliary iterate
memory: running $n=2^k-1$ steps with the recursive \emph{Silver step-size
schedule} $H_k$---which intermittently takes exponentially large steps up to
$1+\rho^{k-2}\asymp n^{p-1}$---attains the worst-case rate $O(n^{-p})$, where
\begin{equation}\label{eq:silver-consts}
  \rho \;:=\; 1+\sqrt{2},
  \qquad
  p \;:=\; \log_2\rho \;=\; 1.27155\ldots,
  \qquad
  \nu \;:=\; \frac{1}{p} \;=\; 0.78644\ldots.
\end{equation}
Subsequent analyses~\cite{GSW,YL,JH} proved that $O(n^{-p})$ is optimal among
all predetermined nonnegative step-size schedules, and earlier papers in the
present series~\cite{L1,L2,L3,L4} showed that achieving this rate imposes
dyadic split-tree entropy rigidity, ordered binary-tree merge-cost identities,
and sharp sequential order sensitivity on $h=(h_1,\dots,h_n)$.

When one moves from $\R^d$ to a smooth Riemannian manifold $(M,g)$, extending
first-order acceleration beyond constant-step Riemannian gradient descent (RGD)
has followed an explicitly Euclideanized blueprint. Beginning with Nesterov-type
estimate sequences and momentum schemes on manifolds~\cite{ZS2,AS,KY,CB1} and
continuing through the recent vector-transported Silver method of Park, Roy,
Siegel, and Bhattacharya~\cite{PRSB}, accelerated Riemannian algorithms store
anchor or auxiliary points and pull gradients and iterates back to a shared
tangent space via parallel or vector transport; in~\cite{PRSB}, the convexity
and smoothness classes themselves are modified relative to an anchored vector
transport. Yet in large-scale numerical computation on curved spaces and
embedded matrix manifolds---such as spheres, Stiefel and Grassmann manifolds,
hyperbolic spaces, and symmetric positive-definite matrix cones~\cite{EAS,AMS,Bou}---practitioners
overwhelmingly favor memoryless, transport-free \emph{retraction gradient
descent}:
\begin{equation}\label{eq:rgd}
  x_i \;=\; \Retr_{x_{i-1}}\!\left(-\frac{h_i}{L}\grad f(x_{i-1})\right)
  \qquad (i=1,\dots,n),
\end{equation}
where $\Retr_x\colon T_x M\to M$ is a smooth retraction ($\Retr_x(0_x)=x$ and
$D\Retr_x(0_x)=\mathrm{id}_{T_x M}$) and the schedule
$h=(h_1,\dots,h_n)\in[0,\infty)^n$ is fixed prior to the first gradient query.

Understanding how~\eqref{eq:rgd} behaves once step sizes leave the classical
short-step interval $h_i\in(0,2)$ requires confronting three geometric
phenomena that have no counterpart in flat Euclidean space:
\begin{enumerate}
  \item \emph{Negative sectional curvature, global smoothness versus unbounded
    gradients, and far-field transit.}
    On a negatively curved Hadamard manifold ($\secK(M)\le -\kappa<0$ in
    dimension $d\ge 2$), diverging geodesic rays inflate the transverse Hessian
    of squared distance $d_M(x,x_\star)^2$ by the curvature factor
    $\zeta_\kappa(r):=\sqrt{\kappa}\,r\coth(\sqrt{\kappa}\,r)$. In the seminal
    complexity analysis of Zhang and Sra~\cite{ZS1}, this triangle-spreading
    factor forced constant step sizes to shrink as $O(1/(\zeta_\kappa(R_0)L))$
    at initial distance $R_0=d_M(x_0,x_\star)$ and degraded global suboptimality
    bounds by $\zeta_\kappa(R_0)$. At the same time, it is widely assumed by
    analogy with $\R^d$ that globally $L$-smooth, geodesically convex functions
    on $\Hyp^d(-\kappa)$ can exhibit arbitrarily large gradients far from
    $x_\star$. Does global geodesic convexity coupled with global
    $L$-smoothness actually permit unbounded gradients under strict negative
    curvature, can parameter-free unit-step RGD ($h_i\equiv 1$) avoid the
    $\zeta_\kappa(R_0)$ penalty altogether, and how fast do long-step Silver
    schedules traverse the far-field hyperbolic zone $R_0\gg\kappa^{-1/2}$?
  \item \emph{Retraction approximations, Riemannian metric choice, and
    fixed-level Taylor-jet renormalization.}
    In classical short-step manifold optimization~\cite{AMS,AM,Bou}, every
    first-order retraction is treated as asymptotically equivalent to the
    geodesic exponential map $\exp_x$ for first-order gradient methods, while
    second-order retractions (whose retraction curves have zero initial
    covariant acceleration) are viewed primarily as tools for Newton or
    trust-region analyses. Under the Silver schedule $H_k$, however, the
    central step size $1+\rho^{k-2}$ grows unboundedly with the block depth~$k$
    and relies on exact linear pre-damping by the preceding $(2^{k-1}-1)$-step
    sub-block. How do first- and second-order retraction aberrations propagate
    through the recursive composition of $H_k$ at the level of the Taylor jet
    at $x_\star$, and how does the choice of Riemannian metric on a matrix
    manifold such as $\St(m,r)$ affect the order of standard QR and Polar
    retractions?
  \item \emph{Euclidean dyadic capping versus local transport-free acceleration
    on curved manifolds.}
    Because Taylor expansions at $x_\star$ hold as the initial displacement
    tends to zero at each fixed block depth~$k$, infinitesimal jet formulas do
    not by themselves certify finite-displacement trajectories. Moreover, on a
    general manifold satisfying only $|\secK(M)|\le\kappa$, pulling $f$ back to
    $T_{x_\star}M$ via $f\circ\exp_{x_\star}$ cannot control the Euclidean
    Hessian of the pullback, because normal-coordinate Christoffel derivatives
    depend on covariant derivatives $\nabla R$ of the curvature
    tensor~\cite{Kaul}. What is the exact worst-case rate of dyadically capped
    Silver schedules in Euclidean space, and how can one certify single-block
    perturbation bounds and local multi-epoch restarted acceleration for
    transport-free RGD~\eqref{eq:rgd} on $(M,g)$ under $|\secK(M)|\le\kappa$
    alone, without assuming bounds on $\nabla R$?
\end{enumerate}

\begin{table}[t]
\centering
\caption{Summary of curvature, retraction-jet, and local acceleration regimes
for memoryless gradient descent~\eqref{eq:rgd}. Rows~1--2 hold on Hadamard
manifolds (Theorems~\ref{thm:speed-limit}--\ref{thm:lyapunov} and
Corollary~\ref{cor:unit-rate}; $f_\star:=f(x_\star)$, Row~1 transit on $f_0$
in~\eqref{eq:lncosh-intro}); Rows~3--4 give fixed-level Taylor coefficients of
$M_k$ and $F_k$ at $x_\star$ ($\Hess f(x_\star)=L I$, Theorem~\ref{thm:rg}) as
$k\to\infty$ ($n=2^k-1$); Row~5 is global on $\R^d$ and Rows~6--7 are local
manifold guarantees (Theorem~\ref{thm:accel},
$\delta_{\mathrm{geom}}(\Delta_0)=A_2\Delta_0+(\kappa+A_3)\Delta_0^2$,
$\kappa_f=L/\mu$, $\rho=1+\sqrt{2}$, $p=\log_2\rho\approx 1.2716$,
$\nu=1/p\approx 0.7864$).}
\label{tab:summary}
\footnotesize
\setlength{\tabcolsep}{0pt}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lllll@{}}
\toprule
Regime & Retraction & Schedule & Key invariant & Guarantee / jet scaling \\
\midrule
$\secK\le -\kappa<0$ ($d\ge 2$) & $\exp_x$ & $H_k$ / $\bar h$ & $\norm{\grad f}\le L/\sqrt{\kappa}$ (sharp) & Transit $\Theta((\sqrt{\kappa}R_0)^\nu)$ vs.\ $\Omega(\sqrt{\kappa}R_0)$ \\
$-\kappa\le\secK\le 0$ & $\exp_x$ & $h_i\equiv 1$ & $\Phi_\kappa=d_M+\frac{\sqrt{\kappa}}{L}(f-f_\star)\downarrow$ & Global rate $2L\Phi_\kappa(x_0)^2/(n+4)$ \\
Jet at $x_\star$ ($C^4$) & 1st ($\mathfrak{a}_2\ne 0$) & $H_k$ & $\mu_2=2-\sqrt{2}$ (fixed $k$) & $|m_k^{(2)}|\asymp n^{1/2}$, $|c_k|\asymp n^{1/2-p}$ \\
Jet at $x_\star$ ($C^4$) & 2nd ($\mathfrak{a}_2\equiv 0$) & $H_k$ & $\mu_3=6\sqrt{2}-8$ ($D^2=0$) & $|m_k^{(3)}|\asymp n^{3/2-p}$, $|d_k|\asymp n^{3/2-2p}$ \\
Euclidean $\F_L(\R^d)$ & $\mathrm{id}$ & $H_{K,r}$ & $W(H_{K,r})=2^{K-r}\rho^r$ & Exact rate $(2\cdot 2^{K-r}\rho^r-1)^{-1}$ \\
$|\secK|\le\kappa$, $\F_L$ (local) & general $\Retr$ & $H_r$ & $C_2\rho^{3r}\delta_{\mathrm{geom}}(\Delta_0)\le 1$ & Single-block bound~\eqref{eq:curved-mu0} \\
$|\secK|\le\kappa$, $\F_{\mu,L}$ (local) & general $\Retr$ & $(H_r)^s$ & $\opnorm{\Phi_{a:b}}\le\max(1,\rho^{r-2})$ & $\exp(-c_1 n/\kappa_f^\nu)$ on $B_M(x_\star,R_{\mathrm{acc}})$ \\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Contributions and overview}\label{sec:contrib}

This paper resolves all three questions for standard geodesically convex and
$L$-smooth function classes $\F_L$ and $\F_{\mu,L}$, without vector-transported
function definitions or iterate memory. Table~\ref{tab:summary} summarizes the
resulting regimes across sectional curvature signs, retraction orders, and
step-size schedules.

\para{1. Negative-curvature gradient speed limit, hyperbolic Lyapunov law, and ballistic transit (Section~\ref{sec:curvature})}
Under exact geodesic updates ($\Retr_x=\exp_x$), we prove in
Theorem~\ref{thm:speed-limit} that on any Hadamard manifold $(M,g)$ of dimension
$d\ge 2$ with sectional curvature bounded above by $\secK(M)\le -\kappa<0$,
every globally geodesically convex, $L$-smooth function $f\in\F_L(M)$ satisfies
the universal gradient bound
\begin{equation}\label{eq:speed-limit-intro}
  \sup_{x\in M}\norm{\grad f(x)}_x \;\le\; \frac{L}{\sqrt{\kappa}}.
\end{equation}
Theorem~\ref{thm:speed-limit} requires neither a lower bound on $\secK(M)$ nor
coercivity or existence of a minimizer. Its proof integrates the second
variation of $f$ along intrinsic geodesics of large distance spheres $S(q,r)$,
whose inward normal curvature grows as $\coth(\sqrt{\kappa}\,r)\sqrt{\kappa}$
while sphere radii expand exponentially like $\sinh(\sqrt{\kappa}\,r)$. The
constant $1$ in~\eqref{eq:speed-limit-intro} is sharp---attained pointwise on
hyperbolic space $\Hyp^d(-\kappa)$ by scaled Busemann functions
$(L/\sqrt{\kappa})b_\xi$ and in the supremum by the coercive objective
\begin{equation}\label{eq:lncosh-intro}
  f_0(x) \;:=\; \frac{L}{\kappa}\ln\cosh\!\big(\sqrt{\kappa}\,d_M(x,x_\star)\big)
\end{equation}
---and fails whenever $d=1$ or $M$ splits a flat Riemannian product factor
$\R\times N$ (such as the trace-determinant axis of $\SPD_m$, analyzed in
Example~\ref{ex:busemann-spd}).

When a minimizer $x_\star$ exists and $-\kappa\le\secK(M)\le 0$, we show in
Theorem~\ref{thm:lyapunov}(i) that replacing squared distance $d_M(x,x_\star)^2$
by the unsquared potential
\[
  \Phi_\kappa(x) \;:=\; d_M(x,x_\star) + \frac{\sqrt{\kappa}}{L}\big(f(x)-f(x_\star)\big)
\]
yields a parameter-free, strictly decreasing Lyapunov function along unit-step
RGD ($h_i\equiv 1$). Combining Theorems~\ref{thm:speed-limit}
and~\ref{thm:lyapunov}(i) immediately implies (Corollary~\ref{cor:unit-rate})
that on any pinched Hadamard manifold $-\kappa_2\le\secK(M)\le -\kappa_1<0$
($d\ge 2$), unit-step RGD confines all iterates to
$d_M(x_i,x_\star)\le(1+\sqrt{\kappa_2/\kappa_1})R_0$ and achieves the
curvature-distortion-free global rate
\[
  f(x_n)-f(x_\star)
  \;\le\; \frac{2\big(1+\sqrt{\kappa_2/\kappa_1}\big)^2 L R_0^2}{n+4}
\]
(in particular, $d_M(x_i,x_\star)\le 2R_0$ and $8L R_0^2/(n+4)$ on
$\Hyp^d(-\kappa)$). Furthermore, Theorem~\ref{thm:lyapunov}(ii) establishes
that on the canonical radial objective $f_0$ in~\eqref{eq:lncosh-intro} from
$R_0>\kappa^{-1/2}$, any constant step size $\bar h>0$ needs
$\Omega(\sqrt{\kappa}R_0/\bar h)$ steps to reach $B_M(x_\star,\kappa^{-1/2})$,
whereas the unmodified geodesic Silver schedule $H_k$ compresses ballistic
transit to $\Theta((\sqrt{\kappa}R_0)^\nu)$ steps while keeping every
intermediate iterate inside $B_M(x_\star,R_0)$.

\para{2. Stiefel metric dichotomy and fixed-level Taylor-coefficient renormalization (Section~\ref{sec:retractions})}
Turning to approximate retractions, we characterize their second- and
third-order covariant aberration tensors $\mathfrak{a}_2(x)$ and
$\mathfrak{a}_3(x)$ (Definition~\ref{def:aberration}). On the Stiefel manifold
$\St(m,r)$ ($1\le r\le m$), Proposition~\ref{prop:stiefel} evaluates
$\mathfrak{a}_2$ in closed form for both the QR and Polar retractions under the
Euclidean embedded metric $g_{\mathrm{E}}$ and Edelman--Arias--Smith canonical
metric $g_{\mathrm{c}}$~\cite{EAS}: while QR is strictly first-order under
$g_{\mathrm{E}}$ whenever $2\le r\le m$ (except $\mathrm{SO}(2)$) and Polar is
second-order under $g_{\mathrm{E}}$, the canonical metric's horizontal-vertical
Christoffel coupling $-(I_m-XX^\top)V(X^\top V)$ renders even the Polar
retraction strictly first-order whenever $1<r<m$.

In Theorem~\ref{thm:rg}, we compute the exact normal-coordinate Taylor jet at a
minimizer $x_\star$ (under isotropic Hessian $\Hess f(x_\star)=L I$) of the
$k$-th Silver block map $F_k$ and midpoint map $M_k$ ($n=2^k-1$) at each fixed
block depth~$k$ as initial scale $\varepsilon\downarrow 0$. Because radial
geodesics through $x_\star$ incur zero Riemannian curvature aberration at all
orders, the jet recurrences decouple cleanly from $\secK(M)$ and admit exact
closed forms in $\Q(\sqrt{2})$:
\begin{itemize}
  \item Under a strictly first-order retraction ($\mathfrak{a}_2(x_\star)\ne 0$),
    the quadratic recurrence has dominant eigenvalue $\mu_2 = \rho^{-1}+\rho^{-2}
    = 2-\sqrt{2}$, so as $k\to\infty$ the second-order midpoint Taylor
    coefficient $\frac{1}{2}D^2 M_k(0)[u,u]$ grows as $\Theta((n+1)^{1/2})$ and
    the terminal second-order Taylor coefficient $\frac{1}{2}D^2 F_k(0)[u,u]$
    decays as $\Theta((2-\sqrt{2})^k)=\Theta((n+1)^{1/2-p})$ (compared with the
    linear contraction factor $\rho^{-k}=(n+1)^{-p}$).
  \item Under a second-order retraction ($\mathfrak{a}_2\equiv 0$, under fifth-order
    radial isotropy at $x_\star$), the quadratic jet vanishes
    ($D^2 F_k(0)=D^2 M_k(0)=0$) and the cubic recurrence has eigenvalue
    $\mu_3=\rho^{-1}+\rho^{-3}=6\sqrt{2}-8$, so the third-order midpoint and
    terminal Taylor coefficients scale as $\Theta((n+1)^{3/2-p})$ and
    $\Theta((n+1)^{3/2-2p})$ ($\frac{3}{2}-p\approx 0.2284$).
\end{itemize}
As emphasized in Section~\ref{sec:jet-rg}, Theorem~\ref{thm:rg} fixes $k$ before
letting $\varepsilon\downarrow 0$; controlling trajectories from a fixed
finite displacement $\Delta_0$ requires the uniform perturbation theory of
Section~\ref{sec:accel}.

\para{3. Euclidean capped rate, curved single-block perturbation, and local restarted acceleration (Section~\ref{sec:accel})}
To analyze finite-displacement trajectories on $(M,g)$ under $|\secK(M)|\le\kappa$
alone, we establish two Euclidean operator bounds for $H_r$---universal prefix
non-expansiveness (Lemma~\ref{lem:prefix}) and exact sub-interval propagator
norm $\max_{1\le a\le b\le n_r}\opnorm{\Phi_{a:b}^{(r)}(H_\star)}=\max\{1,\rho^{r-2}\}$
(Proposition~\ref{prop:propagator})---and pair them with a curvature-derivative-free
triangle holonomy linearization (Lemma~\ref{lem:holonomy}) that bypasses Kaul's
$\nabla R$ obstruction. Theorem~\ref{thm:accel} then delivers three distinct
algorithmic guarantees (summarized in Algorithm~1):
\begin{enumerate}
  \item[\textup{(a)}] \emph{Global Euclidean capped rate:} In Euclidean space
    $\R^d$, the dyadically capped schedule $H_{K,r}$ ($0\le r\le K$, length
    $n=2^K-1$, maximum step $\max(1,1+\rho^{r-2})$) is prefix non-expansive and
    attains the exact worst-case rate $(2\cdot 2^{K-r}\rho^r-1)^{-1}$ over
    $\F_L(\R^d)$.
  \item[\textup{(b)}] \emph{Curved single-block perturbation bound:} On $(M,g)$
    with $|\secK(M)|\le\kappa$, a single block $H_r$ from $\Delta_0=d_M(x_0,x_\star)\le R$
    keeps all iterates in $B_M(x_\star,2\Delta_0)$ and satisfies~\eqref{eq:curved-mu0}
    whenever $C_2\rho^{3r}(A_2\Delta_0+(\kappa+A_3)\Delta_0^2)\le 1$.
  \item[\textup{(c)}] \emph{Local restarted accelerated linear convergence:} For
    $f\in C^3\cap\F_{\mu,L}$ ($\mu>0$, $\kappa_f=L/\mu$), periodically restarting
    $H_r$ with $r=\lceil\log_\rho(8\kappa_f+1)\rceil$ ($n_r=\Theta(\kappa_f^\nu)$)
    achieves transport-free linear convergence $\exp(-c_1 n/\kappa_f^\nu)$ inside
    an explicit ball $B_M(x_\star,R_{\mathrm{acc}})$, where eliminating
    first-order retraction aberration ($A_2=0$) on locally symmetric objectives
    ($\nabla\Hess f(x_\star)=0$, such as Stiefel Procrustes in
    Example~\ref{ex:procrustes}) widens $R_{\mathrm{acc}}$ from
    $O(\kappa_f^{-(2+\nu)})$ to $\Omega(\kappa_f^{-3/2})$.
\end{enumerate}

\subsection{Related work and organization}\label{sec:related}

\para{Geodesically convex optimization and negative-curvature complexity}
Foundational treatments of geodesically convex functions and optimization on
manifolds were given by Udri\c{s}te~\cite{Udr}, Absil, Mahony, and
Sepulchre~\cite{AMS}, and Boumal~\cite{Bou}. Zhang and Sra~\cite{ZS1} initiated
nonasymptotic oracle complexity on Hadamard manifolds, obtaining
$O(\zeta_\kappa(R_0)L R_0^2/n)$ suboptimality under curvature-shrunk steps
$h\asymp 1/\zeta_\kappa(R_0)$. Mart\'inez-Rubio, Roux, and Pokutta~\cite{MRP}
showed that unit-step RGD ($h_i\equiv 1$) keeps iterates within
$O(\zeta_\kappa(R_0)R_0)$ on general Hadamard manifolds and within $O(R_0)$ on
hyperbolic space by importing ball-restricted suboptimality bounds
from~\cite{CB2}. Our Theorems~\ref{thm:speed-limit} and~\ref{thm:lyapunov}(i)
and Corollary~\ref{cor:unit-rate} establish the sharp global gradient cap
$L/\sqrt{\kappa}$ under $\secK(M)\le -\kappa<0$ ($d\ge 2$), strict monotonicity
of the linear-in-distance potential $\Phi_\kappa$, and explicit $(1+\sqrt{\kappa_2/\kappa_1})R_0$
confinement with $\zeta_\kappa(R_0)$-free $O(L R_0^2/n)$ convergence on all
pinched Hadamard manifolds. On the lower-bound side, Hamilton and
Moitra~\cite{HM} and Criscitiello and Boumal~\cite{CB1,CB2} proved that negative
curvature obstructs global acceleration for objectives restricted to be smooth
and strongly convex \emph{only on a finite ball} $B_M(x_\star,R)$ when
$d\gtrsim n$ and $\sqrt{\kappa}R\gg 1$ (see also~\cite{Cri,CK}); Section~\ref{sec:boundaries}
explains how Theorem~\ref{thm:speed-limit} reconciles this ball-restricted
barrier with globally $L$-smooth objectives on $\Hyp^d(-\kappa)$.

\para{Riemannian acceleration, retractions, and the Silver-rate program}
Accelerated Riemannian methods based on parallel or vector transport were
developed in~\cite{ZS2,AS,KY,CB1}, and Park, Roy, Siegel, and
Bhattacharya~\cite{PRSB} extended Silver schedules to manifolds and
$2$-Wasserstein space via base-point-anchored vector transport under
transport-modified convexity and smoothness hypotheses. By contrast, our work
analyzes the memoryless, transport-free iteration~\eqref{eq:rgd} directly on
intrinsic geodesically convex classes, building on classical Stiefel and
projection retraction theory~\cite{EAS,AMS,AM,Bou}. Within the Silver-rate
series~\cite{L1,L2,L3,L4},~\cite{L1} proves split-tree entropy
rigidity,~\cite{L2} analyzes R\'enyi and Hausdorff step-size geometry,~\cite{L3}
characterizes arithmetic tensor costs of merge ties on ordered binary trees,
and~\cite{L4} determines the information cost of step order from local window
counts. Section~\ref{sec:boundaries} connects the Euclidean capped schedule
$H_{K,r}$ to the parameterized tree join of~\cite{L3} and the spacing-$2^r$
marker quotient of~\cite{L4}, while explaining why multi-block curved chaining
without strong convexity remains open.

\para{Organization}
Section~\ref{sec:prelim} sets up Riemannian comparison tools, covariant
retraction aberrations, Stiefel connections, and Euclidean composition
certificates. Section~\ref{sec:curvature} proves the negative-curvature speed
limit (Theorem~\ref{thm:speed-limit}), hyperbolic Lyapunov monotonicity and
ballistic transit (Theorem~\ref{thm:lyapunov}), and curvature-penalty-free
unit-step convergence (Corollary~\ref{cor:unit-rate}).
Section~\ref{sec:retractions} establishes the Stiefel metric aberration
dichotomy (Proposition~\ref{prop:stiefel}) and exact fixed-level Taylor-jet
renormalization (Theorem~\ref{thm:rg}). Section~\ref{sec:accel} proves Silver
propagator bounds, triangle holonomy linearization, and our Euclidean capped and
local manifold acceleration guarantees (Algorithm~1 and Theorem~\ref{thm:accel}),
illustrated on Stiefel Procrustes problems. Section~\ref{sec:boundaries}
discusses geometric boundaries and open problems. Technical Stiefel connection
and retraction expansions, inhomogeneous $\Q(\sqrt{2})$ coefficient algebra, and
explicit holonomy and join-slack constants are deferred to
Appendices~\ref{app:stiefel}--\ref{app:constants}.

\section{Preliminaries, Retraction Jets, and Schedule Certificates}\label{sec:prelim}

\subsection{Riemannian geometry and geodesically convex smooth classes}\label{sec:prelim-geom}

Throughout this paper, $(M,g)$ denotes a connected, complete, smooth
($C^\infty$) Riemannian manifold of finite dimension $d\ge 1$. To ensure that
every symbol is defined prior to use, we fix the following notation:
\begin{itemize}
\setlength{\itemsep}{2pt plus 1pt minus 1pt}
\item \emph{Metric, distance, and balls.} At $x\in M$, we write
$\ip{u}{v}_x=g_x(u,v)$ and $\norm{u}_x=\sqrt{\ip{u}{u}_x}$ for tangent vectors
$u,v\in T_x M$ (omitting the subscript $x$ when clear from context), $d_M(x,y)$
for intrinsic Riemannian distance, $B_M(x,R)=\{y\in M:d_M(x,y)<R\}$ for the open
geodesic ball of radius $R>0$, and $S(x,R)=\{y\in M:d_M(x,y)=R\}$ for the
geodesic sphere.
\item \emph{Connection, curvature, and exponential map.} We denote by $\nabla$
the Levi-Civita connection of $(M,g)$, and by $R$ and $\secK$ the Riemann
curvature tensor and sectional curvature of any $2$-plane spanned by linearly
independent $u,v\in T_x M$:
\[
  R(X,Y)Z \;=\; \nabla_X\nabla_Y Z - \nabla_Y\nabla_X Z - \nabla_{[X,Y]}Z,
  \qquad
  \secK(u\wedge v) \;=\; \frac{\ip{R(u,v)v}{u}_x}{\sq{u}_x\sq{v}_x-\ip{u}{v}_x^2}.
\]
The geodesic exponential map at $x$ is $\exp_x\colon T_x M\to M$ with
injectivity radius $\inj(x)>0$. On $B_M(x,\inj(x))$, its smooth inverse is the
logarithmic map $\Log_x=\exp_x^{-1}\colon B_M(x,\inj(x))\to T_x M$, and whenever
$x,y\in M$ are joined by a unique minimizing geodesic we write
$\Gamma_{x\to y}\colon T_x M\to T_y M$ for parallel transport along that
geodesic.
\item \emph{Hadamard manifolds.} A \emph{Hadamard manifold} is a complete,
simply connected Riemannian manifold satisfying $\secK(M)\le 0$ everywhere. By
the Cartan--Hadamard theorem~\cite[Chapter~1]{CE}, $\exp_x\colon T_x M\to M$ is
a global diffeomorphism ($\inj(x)=+\infty$) for every $x\in M$, and every pair
of points in $M$ is joined by a unique geodesic.
\item \emph{Operators and valuations.} For a multilinear or linear operator $A$
between normed tangent spaces, $\opnorm{A}$ denotes its induced operator norm
($\opnorm{A}=\sup_{\norm{u}=1}\norm{Au}$ for linear $A$, and
$\opnorm{T}=\sup_{\norm{u}=\norm{v}=\norm{w}=1}|T(u,v,w)|$ for trilinear or
$(1,2)$-tensors such as $\nabla\Hess f(x)$ or $\mathfrak{a}_2(x)$). For an
integer $i\ge 1$, $v_2(i)$ denotes its $2$-adic valuation (the largest integer
$j\ge 0$ dividing $i$ by $2^j$). We write $a\lesssim b$ when $a\le C b$ for a
universal constant $C>0$, and $O_k(\cdot)$ when the implied constant may depend
on a fixed parameter~$k$.
\end{itemize}

An open subset $U\subseteq M$ is \emph{uniquely geodesically convex} if every
pair $x,y\in U$ is joined in $M$ by a unique minimizing geodesic and that
segment lies entirely in~$U$. On any Hadamard manifold, $U=M$ and every metric
ball $B_M(x_\star,R)$ are uniquely geodesically convex; on a general manifold
satisfying $|\secK(M)|\le\kappa$ on $B_M(x_\star,2R)$ with $\inj(x_\star)>2R$,
Whitehead's convexity theorem~\cite[Chapter~5]{CE} ensures that $B_M(x_\star,R)$
is uniquely geodesically convex whenever $\sqrt{\kappa}\,R<\pi/4$.

For parameters $0\le\mu\le L$ with $L>0$, a differentiable function
$f\colon U\to\R$ on a uniquely geodesically convex open set $U\subseteq M$
belongs to the class $\F_{\mu,L}(U)$ ($\mu$-strongly geodesically convex and
$L$-smooth on~$U$) if for all $x,y\in U$,
\begin{equation}\label{eq:smooth-gconv}
  \frac{\mu}{2}d_M(x,y)^2
  \;\le\; f(y)-f(x)-\ip{\grad f(x)}{\Log_x(y)}_x
  \;\le\; \frac{L}{2}d_M(x,y)^2
\end{equation}
and parallel-transported gradients satisfy the Lipschitz condition
\begin{equation}\label{eq:grad-lip}
  \big\lVert\Gamma_{y\to x}\grad f(y)-\grad f(x)\big\rVert_x
  \;\le\; L\,d_M(x,y)
  \qquad \forall x,y\in U.
\end{equation}
We abbreviate $\F_L(U):=\F_{0,L}(U)$ when $\mu=0$. When $f\in C^2(U)$, its
Riemannian Hessian $\Hess f(x)\colon T_x M\to T_x M$, defined by
$\Hess f(x)[v]:=\nabla_v\grad f(x)$ with quadratic form
$\Hess f(x)(u,v):=\ip{\Hess f(x)[u]}{v}_x$, is self-adjoint, and
$f\in\F_{\mu,L}(U)$ holds if and only if
\[
  \mu\,I_{T_x M} \;\preceq\; \Hess f(x) \;\preceq\; L\,I_{T_x M}
  \qquad \forall x\in U;
\]
see~\cite[Chapter~11]{Bou}. Along any unit-speed geodesic $\gamma$ in $U$, the
first derivative $(f\circ\gamma)'(t)=\ip{\grad f(\gamma(t))}{\dot\gamma(t)}$ is
nondecreasing when $f\in\F_L(U)$, and $(f\circ\gamma)''(t)=\Hess f(\dot\gamma(t),\dot\gamma(t))$
when $f\in C^2(U)$. In particular, whenever $x\in U$ and the unit-step geodesic
update $x^+=\exp_x(-(1/L)\grad f(x))$ lies in~$U$, evaluating the upper bound
in~\eqref{eq:smooth-gconv} at $y=x^+$ ($\Log_x(x^+)=-(1/L)\grad f(x)$) yields
the classical unit-step descent inequality
\begin{equation}\label{eq:unit-descent}
  f(x^+) \;\le\; f(x) - \frac{1}{2L}\sq{\grad f(x)}_x.
\end{equation}

We restate two standard comparison theorems of Riemannian geometry that
underpin our hyperbolic and bounded-curvature analyses; see Cheeger and
Ebin~\cite[Chapters~1--2]{CE}.

\begin{lemma}[Toponogov hinge and radial Hessian comparison~\cite{CE}]\label{lem:toponogov}
Let $(M,g)$ be a Hadamard manifold and let $\kappa>0$ be a curvature bound.
\begin{enumerate}
\item[\textup{(i)}] If $\secK(M)\ge -\kappa$, then for every geodesic hinge at
$x\in M$ formed by $y=\exp_x(u)$ and $z=\exp_x(v)$ with side lengths
$r=\norm{u}_x>0$ and $s=\norm{v}_x>0$ and hinge angle $\theta\in[0,\pi]$
($\cos\theta=\ip{u}{v}_x/(rs)$),
\[
  \cosh\!\big(\sqrt{\kappa}\,d_M(y,z)\big)
  \;\le\; \cosh(\sqrt{\kappa}\,r)\cosh(\sqrt{\kappa}\,s)
          - \sinh(\sqrt{\kappa}\,r)\sinh(\sqrt{\kappa}\,s)\cos\theta.
\]
\item[\textup{(ii)}] If $-\kappa\le\secK(M)\le 0$, then for every pole
$x_\star\in M$ and every $x\ne x_\star$ at distance $r=d_M(x,x_\star)$, the
radial distance $\rho_{x_\star}=d_M(\cdot,x_\star)$ has radial Hessian
$\Hess\rho_{x_\star}[\grad\rho_{x_\star}]=0$ and satisfies
\[
  \frac{1}{r}\sq{v}_x
  \;\le\; \Hess\rho_{x_\star}(x)(v,v)
  \;\le\; \sqrt{\kappa}\coth(\sqrt{\kappa}\,r)\,\sq{v}_x
  \qquad \forall v\perp\grad\rho_{x_\star}(x).
\]
\end{enumerate}
\end{lemma}

\begin{lemma}[Rauch Jacobi comparison and Berger's curvature inequality~\cite{CE}]\label{lem:rauch-berger}
Let $(M,g)$ satisfy $|\secK(M)|\le\kappa$ ($\kappa\ge 0$) on $B_M(x_\star,2R)$
with $\inj(x_\star)>2R$. The following estimates hold:
\begin{enumerate}
\item[\textup{(i)}] For any unit vector $e\in T_{x_\star}M$, any
$w\in T_{x_\star}M$ orthogonal to $e$, and any $0<\tau<2R$, the normal Jacobi
field $J(\tau)=d(\exp_{x_\star})_{\tau e}(\tau w)$ along
$\tau\mapsto\exp_{x_\star}(\tau e)$ satisfies
\[
  \norm{J(\tau)}
  \;\le\; \frac{\sinh(\sqrt{\kappa}\,\tau)}{\sqrt{\kappa}}\norm{w}_{x_\star}
\]
(interpreted as $\tau\norm{w}_{x_\star}$ when $\kappa=0$).
\item[\textup{(ii)}] At every point of $B_M(x_\star,2R)$ and for all tangent
vectors $X,Y,Z$,
\[
  \norm{R(X,Y)Z} \;\le\; \frac{4}{3}\kappa\,\norm{X\wedge Y}\,\norm{Z},
  \qquad
  \norm{X\wedge Y} \;:=\; \sqrt{\sq{X}\sq{Y}-\ip{X}{Y}^2}.
\]
\end{enumerate}
\end{lemma}

\subsection{Retractions, covariant aberration tensors, and Stiefel connections}\label{sec:prelim-retr}

To quantify how a practical retraction $\Retr_x\colon T_x M\to M$ deviates from
true geodesic motion $\exp_x$ under large step sizes, we work with the local
pullback of $\Retr_x$ into normal coordinates at~$x$.

\begin{definition}[Retractions and covariant aberration tensors]\label{def:aberration}
A smooth bundle map $\Retr\colon TM\to M$, $v\in T_x M\mapsto\Retr_x(v)$, is a
\emph{retraction} if $\Retr_x(0_x)=x$ and $D\Retr_x(0_x)=\mathrm{id}_{T_x M}$
for every $x\in M$~\cite[Chapter~4]{AMS}. On the open neighborhood
$\Retr_x^{-1}(B_M(x,\inj(x)))$ of $0_x\in T_x M$, the normal-coordinate pullback
$\psi_x(v):=\Log_x(\Retr_x(v))\in T_x M$ is smooth with $\psi_x(0)=0$ and
$D\psi_x(0)=\mathrm{id}_{T_x M}$. Its second and third symmetric derivatives at
the origin define the \emph{covariant aberration tensors}
\begin{equation}\label{eq:aberrations}
  \mathfrak{a}_2(x)[v,v]
  \;:=\; \left.\frac{d^2}{dt^2}\right|_{t=0}\Log_x\big(\Retr_x(tv)\big),
  \qquad
  \mathfrak{a}_3(x)[v,v,v]
  \;:=\; \left.\frac{d^3}{dt^3}\right|_{t=0}\Log_x\big(\Retr_x(tv)\big),
\end{equation}
so that $\Log_x(\Retr_x(v))=v+\frac{1}{2}\mathfrak{a}_2(x)[v,v]
+\frac{1}{6}\mathfrak{a}_3(x)[v,v,v]+O(\norm{v}_x^4)$ as $v\to 0$. A retraction
is \emph{second-order} if $\mathfrak{a}_2(x)\equiv 0$ on~$M$, and
\emph{strictly first-order at $x$} if $\mathfrak{a}_2(x)\ne 0$.
\end{definition}

Geometrically, for the retraction curve $\gamma_v(t):=\Retr_x(tv)$, Riemannian
normal coordinates centered at $x$ have vanishing Christoffel symbols at the
origin, so $\mathfrak{a}_2(x)[v,v]=\nabla_{\dot\gamma_v}\dot\gamma_v(0)$ is
precisely the initial intrinsic Levi-Civita acceleration of~$\gamma_v$. When
$\mathfrak{a}_2(x)=0$, the vanishing of symmetrized radial derivatives of
normal-coordinate Christoffel symbols at the origin likewise identifies
$\mathfrak{a}_3(x)[v,v,v]=\nabla_{\dot\gamma_v}\nabla_{\dot\gamma_v}\dot\gamma_v(0)$
with the initial covariant jerk. For the exact exponential map
$\Retr_x=\exp_x$, $\psi_x(v)=v$ is linear, so $\mathfrak{a}_2\equiv 0$ and
$\mathfrak{a}_3\equiv 0$ identically. Crucially, because $\Log_x$ and $\nabla$
depend on the Riemannian metric~$g$, the order of a fixed smooth manifold map
$\Retr\colon TM\to M$ is \emph{not} purely differential-topological: changing
the Riemannian metric on~$M$ changes $\mathfrak{a}_2$.

On the Stiefel manifold $\St(m,r)=\{X\in\R^{m\times r}:X^\top X=I_r\}$
($1\le r\le m$) with tangent space
$T_X\St(m,r)=\{V\in\R^{m\times r}:X^\top V+V^\top X=0\}$, two Riemannian metrics
are standard in numerical linear algebra~\cite{EAS,AMS}: the \emph{Euclidean
embedded metric} $g_{\mathrm{E}}$ and the \emph{canonical metric}
$g_{\mathrm{c}}$ inherited from the quotient $\mathrm{O}(m)/\mathrm{O}(m-r)$,
\begin{equation}\label{eq:stiefel-metrics}
  \ip{U}{W}_{\mathrm{E}} \;:=\; \tr(U^\top W),
  \qquad
  \ip{U}{W}_{\mathrm{c}} \;:=\; \tr\!\left(U^\top\Big(I_m-\frac{1}{2}XX^\top\Big)W\right).
\end{equation}
Notice that $g_{\mathrm{c}}$ weighs horizontal directions
$(I_m-XX^\top)V$ equally with $g_{\mathrm{E}}$ while halving the squared norm of
vertical skew-symmetric rotations $XA$ ($A^\top=-A$) so as not to double-count
pairs of columns. We record the corresponding Levi-Civita covariant
accelerations below; for completeness, a self-contained derivation from
Koszul's formula is provided in Appendix~\ref{app:stiefel-acc}.

\begin{lemma}[Stiefel covariant acceleration~\cite{EAS,AMS}]\label{lem:stiefel-acc}
Let $\gamma\colon(-\varepsilon,\varepsilon)\to\St(m,r)$ be a smooth curve with
$\gamma(0)=X$ and $\dot\gamma(0)=V\in T_X\St(m,r)$, and write
$\sym(A):=\frac{1}{2}(A+A^\top)$. Under the Euclidean embedded metric
$g_{\mathrm{E}}$ and canonical metric $g_{\mathrm{c}}$
in~\eqref{eq:stiefel-metrics}, the initial Levi-Civita accelerations of
$\gamma$ are
\begin{align}
  \nabla^{\mathrm{E}}_{\dot\gamma}\dot\gamma(0)
  &\;=\; P_{T_X}\!\big(\ddot\gamma(0)\big)
  \;:=\; \ddot\gamma(0) - X\sym\!\big(X^\top\ddot\gamma(0)\big),\label{eq:acc-euc}\\
  \nabla^{\mathrm{c}}_{\dot\gamma}\dot\gamma(0)
  &\;=\; \ddot\gamma(0) + V V^\top X + X\big((X^\top V)^2 + V^\top V\big).\label{eq:acc-can}
\end{align}
\end{lemma}

\subsection{Silver schedules, dyadic capping, and Euclidean composition certificates}\label{sec:prelim-silver}

With $\rho=1+\sqrt{2}$ ($\rho^2=2\rho+1$ and $\rho^{-1}=\sqrt{2}-1$), the
\emph{Silver schedule} $H_k$ of block level $k\ge 0$ has length $n_k:=2^k-1$
and is defined recursively by
\begin{equation}\label{eq:silver-def}
  H_0 \;=\; (),
  \qquad
  H_{k+1} \;=\; \big(H_k,\,1+\rho^{k-1},\,H_k\big)
  \qquad (k\ge 0).
\end{equation}
By induction on $k$, the $i$-th entry of $H_k$ ($1\le i\le 2^k-1$) depends only
on the $2$-adic valuation of~$i$, namely $h_i=1+\rho^{v_2(i)-1}$; in particular,
$H_k$ is a palindrome ($h_{2^k-i}=h_i$) and its \emph{schedule scale}
$W(h):=1+\sum_i h_i$ satisfies $W(H_k)=\rho^k$~\cite{AP2,L1}. For integers
$0\le r\le K$, we define the \emph{dyadically capped Silver schedule} $H_{K,r}$
recursively by
\begin{equation}\label{eq:capped-def}
  H_{r,r} \;=\; H_r,
  \qquad
  H_{k+1,r} \;=\; \big(H_{k,r},\,1,\,H_{k,r}\big)
  \qquad (r\le k<K).
\end{equation}
Unrolling~\eqref{eq:capped-def} shows that $H_{K,r}$ has length $2^K-1$, entries
$h_i^{(K,r)}=1+\rho^{v_2(i)-1}$ when $v_2(i)\le r$ and $h_i^{(K,r)}=1$ when
$v_2(i)>r$, maximum step $\max(1,1+\rho^{r-2})$, and total scale
$W(H_{K,r})=2^{K-r}\rho^r$. At the two extremes, $H_{K,0}=(1,1,\dots,1)$ is
$(2^K-1)$-step unit gradient descent ($W=2^K$), while $H_{K,K}=H_K$ is the
uncapped Silver schedule ($W=\rho^K$).

In Euclidean space $(\R^d,\norm{\cdot})$, denote by $\Out(h,y_0)$ the terminal
iterate $y_n$ of~\eqref{eq:rgd} ($\Retr_y(v)=y+v$) from $y_0\in\R^d$, and define
the normalized worst-case suboptimality
\begin{equation}\label{eq:euc-err}
  \E_n(h)
  \;:=\; \sup\left\{
    \frac{2\big(f(\Out(h,y_0))-f(y_\star)\big)}{L\sq{y_0-y_\star}}
    \,:\, d\ge 1,\; f\in\F_L(\R^d),\; \nabla f(y_\star)=0,\; y_0\ne y_\star
  \right\}.
\end{equation}
For $H_k$, Altschuler and Parrilo~\cite{AP2} established the exact value
$\E_{2^k-1}(H_k)=(2\rho^k-1)^{-1}$. Both our Euclidean propagator norm bounds
and our curved single-block perturbation analysis build on the recursive
co-coercive composition certificate of~\cite{AP2,GSW}, restated below in the
explicit algebraic form of~\cite[Appendix~A]{L1}.

\begin{lemma}[Euclidean universal composition and certificate identities~\cite{AP2,GSW,L1}]\label{lem:euc-comp}
For $f\in\F_1(\R^d)$ and any point $z\in\R^d$, define $v_z:=\nabla f(z)$, the
unit-step point $u_z:=z-v_z$, and the shifted value
$F_z:=f(z)-\frac{1}{2}\sq{v_z}$. For $W>0$ and $s_0,q,z\in\R^d$, put
$B(y,z):=F_y-F_z-\ip{v_z}{u_y-u_z}$ and
\begin{equation}\label{eq:cert}
  C_W(s_0,q;z) \;:=\; \sq{s_0-u_z}-\sq{u_q-u_z}-W^2\sq{v_q}-2W(F_q-F_z),
\end{equation}
writing $s_0\xrightarrow{W}q$ whenever $C_W(s_0,q;z)\ge 0$ for all $z\in\R^d$.
Then the following statements hold:
\begin{enumerate}
\item[\textup{(i)}] Co-coercivity of $\nabla f$ on $\F_1(\R^d)$ is equivalent to
$B(y,z)\ge 0$ for all $y,z\in\R^d$, and $C_1(z,z;y)=2B(y,z)\ge 0$ (so
$z\xrightarrow{1}z$ at base scale $W=1$).
\item[\textup{(ii)}] Given $X,Y>0$, $b\ge 0$, and $W=X+b+Y$, the composition
implication $\big(s_0\xrightarrow{X}m$ and $u_m-b v_m\xrightarrow{Y}q\implies
s_0\xrightarrow{W}q\big)$ holds across all $f\in\F_1(\R^d)$ if and only if
$bW\le XY$. In the balanced Silver case $X=Y=\rho^{k-1}$, $b=\rho^{k-2}$,
$W=\rho^k$ ($bW=XY$), setting $\bar m^+:=u_m-b v_m$ yields the exact algebraic
identity
\begin{equation}\label{eq:join-id}
\begin{aligned}
  C_W(s_0,q;z)
  &\;=\; C_X(s_0,m;z) + C_X(\bar m^+,q;z) + 2b\,B(z,m)\\
  &\quad + \rho\Big(C_X(\bar m^+,q;m) + C_X(\bar m^+,q;q) + 2b\,B(q,m)\Big),
\end{aligned}
\end{equation}
whence $z\xrightarrow{\rho^j}\Out(H_j,z)$ holds for every $j\ge 0$ and
$z\in\R^d$.
\item[\textup{(iii)}] Evaluating~\eqref{eq:cert} at any minimizer $y_\star$ of
$f$ ($v_{y_\star}=0$, $u_{y_\star}=y_\star$, $F_{y_\star}=f(y_\star)$) gives
\begin{equation}\label{eq:sq-comp}
  \sq{s_0-y_\star} - (4W-2)\big(f(q)-f(y_\star)\big)
  \;=\; C_W(s_0,q;y_\star) + 2(W-1)B(y_\star,q) + \sq{q-y_\star-W v_q}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{example}[Low-order Silver blocks, pre-damping, and dyadic capping on $\R$]\label{ex:low-silver}
Unrolling~\eqref{eq:silver-def} for $k=1,2,3$ produces
\[
  H_1 = (\sqrt{2}),
  \qquad
  H_2 = (\sqrt{2},\,2,\,\sqrt{2}),
  \qquad
  H_3 = (\sqrt{2},\,2,\,\sqrt{2},\,2+\sqrt{2},\,\sqrt{2},\,2,\,\sqrt{2}).
\]
On the one-dimensional quadratic family $f_\lambda(y)=\frac{\lambda}{2}y^2$
($0\le\lambda\le 1$, $L=1$), a single step $h$ multiplies $y$ by $1-h\lambda$.
Notice why the over-relaxed central step $h_4 = 1+\rho = 2+\sqrt{2}\approx 3.414 > 2$
in $H_3$ does not destabilize stiff eigenmodes near $\lambda=1$: the preceding
three-step block $H_2$ pre-damps $y_0$ by the polynomial
$P_2(\lambda)=(1-\sqrt{2}\lambda)^2(1-2\lambda)$, which satisfies
$|P_2(1)|=(\sqrt{2}-1)^2 = \rho^{-2} \approx 0.1716$ (and more generally
$\sup_{\lambda\in[0,1]}\lambda|P_{k-1}(\lambda)|\le\rho^{-(k-1)}$ by
Lemma~\ref{lem:prefix} below). Thus at $\lambda=1$ the midpoint step
$y_4 = (1-(2+\sqrt{2}))y_3 = -\rho y_3$ has magnitude $\rho\cdot\rho^{-2}|y_0|
=\rho^{-1}|y_0|<|y_0|$, remaining inside $[-|y_0|,|y_0|]$! By contrast, if one
applied $h=2+\sqrt{2}$ first without $H_2$'s pre-damping, $\lambda=1$ would
jump to $-\rho y_0\approx -2.414 y_0$. Meanwhile, capping at level $r=1$ gives
$H_{3,1}=(\sqrt{2},1,\sqrt{2},1,\sqrt{2},1,\sqrt{2})$, where every factor has
$h_i\le\sqrt{2}<2$, replacing multiplicative Silver gains $\rho^3=7+5\sqrt{2}\approx 14.07$
by additive scale accumulation $W(H_{3,1})=4\rho=4+4\sqrt{2}\approx 9.66$.
\end{example}

\section{Negative Curvature Speed Limits, Hyperbolic Lyapunov Law, and Ballistic Transit}\label{sec:curvature}

On Euclidean space $\R^d$, the isotropic quadratic $f(x)=\frac{L}{2}\sq{x-x_\star}$
belongs to $\F_L(\R^d)$ and has unbounded gradient $\norm{\nabla f(x)}=L\norm{x-x_\star}\to\infty$
as $\norm{x-x_\star}\to\infty$. On hyperbolic space $\Hyp^d(-\kappa)$ in
dimension $d\ge 2$, the naive analogue $\frac{L}{2}d_M(x,x_\star)^2$ is globally
geodesically strongly convex, yet fails to be globally $L$-smooth: by
Lemma~\ref{lem:toponogov}(ii), its Hessian along directions tangent to the
geodesic sphere $S(x_\star,r)$ equals $L\sqrt{\kappa}\,r\coth(\sqrt{\kappa}\,r)\to\infty$
as $r\to\infty$. One might try to evade transverse sphere expansion by composing
a one-dimensional quadratic with a horospherical Busemann function $b_\xi(x)$
(whose gradient has unit norm everywhere and whose Hessian
$\sqrt{\kappa}(g-db_\xi\otimes db_\xi)$ is globally bounded); however, setting
$\phi(x)=\frac{L}{2}b_\xi(x)^2$ produces
\[
  \Hess\phi(x) \;=\; L\big(db_\xi\otimes db_\xi + b_\xi(x)\Hess b_\xi(x)\big),
\]
whose transverse eigenvalue $L\sqrt{\kappa}\,b_\xi(x)$ still diverges to
$+\infty$ on $\{b_\xi\to +\infty\}$ and becomes strictly negative (destroying
convexity) on $\{b_\xi<0\}$. Our first flagship theorem proves that no smooth
geodesically convex construction can escape this geometric obstruction: strict
negative sectional curvature in dimension $d\ge 2$ imposes a universal upper
speed limit $L/\sqrt{\kappa}$ on $\norm{\grad f}$.

\subsection{Universal gradient speed limit on negatively curved Hadamard manifolds}\label{sec:speed}

We begin with a direct Wronskian comparison for distance spheres on Hadamard
manifolds satisfying $\secK(M)\le -1$, requiring no lower sectional curvature
bound.

\begin{lemma}[Radial Wronskian comparison]\label{lem:wronskian}
Let $(M,g)$ be a Hadamard manifold of dimension $d\ge 2$ with $\secK(M)\le -1$.
Fix $q\in M$ and put $\rho_q(x):=d_M(x,q)$ for $x\ne q$. For every unit vector
$u\in T_q M$, every $w\in T_q M$ orthogonal to $u$, and every $r>0$, the normal
Jacobi field $J(\tau):=d(\exp_q)_{\tau u}(\tau w)$ along
$\gamma_u(\tau)=\exp_q(\tau u)$ satisfies
\begin{equation}\label{eq:rauch-hess}
  \norm{J(r)} \;\ge\; \norm{w}\sinh r,
  \qquad
  \Hess\rho_q\big(\gamma_u(r)\big)(v,v) \;\ge\; \coth r\,\sq{v}
  \quad \forall v\perp \dot\gamma_u(r).
\end{equation}
\end{lemma}
\begin{proof}
Assume $w\ne 0$ (otherwise the first bound is immediate). Because $\exp_q$ is a
global diffeomorphism and $J$ is a nontrivial normal Jacobi field with $J(0)=0$
and $J'(0)=w$ (primes denoting covariant differentiation along $\gamma_u$),
$\varphi(\tau):=\norm{J(\tau)}>0$ is smooth on $(0,\infty)$ with
$\lim_{\tau\downarrow 0}\varphi(\tau)=0$ and
$\lim_{\tau\downarrow 0}\varphi'(\tau)=\norm{w}$. By Gauss's lemma,
$J(\tau)\perp\dot\gamma_u(\tau)$ for all $\tau>0$. Differentiating
$\varphi(\tau)\varphi'(\tau)=\ip{J(\tau)}{J'(\tau)}$, using Cauchy--Schwarz
$\varphi'(\tau)^2\le\sq{J'(\tau)}$ and the Jacobi equation
$J''(\tau)+R(J(\tau),\dot\gamma_u(\tau))\dot\gamma_u(\tau)=0$, gives
\begin{align*}
  \varphi(\tau)\varphi''(\tau)
  &\;=\; \sq{J'(\tau)}-\varphi'(\tau)^2
         - \ip{R(J(\tau),\dot\gamma_u(\tau))\dot\gamma_u(\tau)}{J(\tau)}\\
  &\;\ge\; -\secK\big(J(\tau)\wedge\dot\gamma_u(\tau)\big)\,\varphi(\tau)^2
   \;\ge\; \varphi(\tau)^2,
\end{align*}
so $\varphi''(\tau)\ge\varphi(\tau)$ on $(0,\infty)$. Consequently, the
Wronskian $W(\tau):=\varphi'(\tau)\sinh\tau-\varphi(\tau)\cosh\tau$ satisfies
$W(0)=0$ and $W'(\tau)=(\varphi''(\tau)-\varphi(\tau))\sinh\tau\ge 0$, whence
$W(\tau)\ge 0$ and $(\varphi(\tau)/\sinh\tau)'=W(\tau)/\sinh^2\tau\ge 0$ for all
$\tau>0$. Letting $\tau\downarrow 0$ yields $\varphi(r)/\sinh r\ge\norm{w}$,
proving the first bound in~\eqref{eq:rauch-hess}. Finally, any nonzero
$v\perp\dot\gamma_u(r)$ has the form $v=J(r)$ for a unique $w\in u^\perp\setminus\{0\}$,
so the second variation of radial distance gives
\begin{align*}
  \Hess\rho_q\big(J(r),J(r)\big)
  &\;=\; \ip{\nabla_{J(r)}\grad\rho_q}{J(r)}
   \;=\; \ip{J'(r)}{J(r)}\\
  &\;=\; \varphi(r)\varphi'(r)
   \;\ge\; \coth r\,\varphi(r)^2
   \;=\; \coth r\,\sq{v}.\qedhere
\end{align*}
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small]
  \begin{scope}[shift={(0,0)}]
    \coordinate (Q) at (0.0,0.0);
    \fill[ink!8] (Q) -- (18:4.4) arc (18:-18:4.4) -- cycle;
    \draw[thin,ink!45] (Q) -- (18:4.6);
    \draw[thin,ink!45] (Q) -- (-18:4.6);
    \draw[thick,ink!65,dashed] (18:1.55) arc (18:-18:1.55);
    \draw[very thick,ink] (19:4.2) arc (19:-19:4.2);
    \draw[very thick,rust,->] (0:1.55) -- (0:2.45) node[above,pos=0.62] {$e_1$};
    \draw[thick,ink,->] (Q) -- (0:4.2);
    \draw[thick,rust,->] (11:4.2) -- (11:3.52);
    \draw[thick,rust,->] (-11:4.2) -- (-11:3.52);
    \node[rust,anchor=west] at (4.26,0.72) {$\nabla_{\dot\sigma_r}\dot\sigma_r=-\Hess\rho_q\,E_r$};
    \node[ink,anchor=west] at (4.26,-0.55) {$S(q,r),\;\ell_r=\alpha_0\sinh r$};
    \fill[ink] (Q) circle (1.6pt) node[left] {$q$};
    \fill[rust] (1.55,0) circle (1.8pt) node[below left] {$x_0$};
    \fill[ink] (4.2,0) circle (1.8pt) node[below right] {$z_r$};
    \node[ink] at (1.55,-0.78) {$S(q,1)$};
    \node[ink!85] at (2.95,0.68) {$\mathcal C_r$};
  \end{scope}

  \begin{scope}[shift={(8.4,-1.55)}]
    \draw[thin,->] (0,0) -- (5.5,0) node[right] {$k$};
    \draw[thin,->] (0,0) -- (0,3.2) node[above] {$\log_{10} d_M(x_n,x_\star)$};
    \foreach \val/\lbl in {-3/$-3$,-2/$-2$,-1/$-1$,0/$0$,1/$1$,2/$2$}{
      \pgfmathsetmacro{\yy}{(\val+3)*0.54545}
      \draw[thin] (-0.07,\yy) -- (0.07,\yy) node[left=3pt] {\footnotesize \lbl};
    }
    \foreach \kk in {1,2,3,4,5,6,7}{
      \pgfmathsetmacro{\xx}{0.72*\kk}
      \draw[thin] (\xx,-0.07) -- (\xx,0.07) node[below=2pt] {\footnotesize $\kk$};
    }
    \draw[thin,densely dashed,rust!70] (4.09,0) -- (4.09,3.05);
    \node[rust,anchor=south] at (4.09,3.03) {\footnotesize $\rho^k=R_0$};

    \draw[thick,ink,dashed]
      (0.72,2.822) -- (1.44,2.818) -- (2.16,2.812) -- (2.88,2.798)
      -- (3.60,2.769) -- (4.32,2.695) -- (5.04,2.379);
    \foreach \xx/\yy in {0.72/2.822,1.44/2.818,2.16/2.812,2.88/2.798,3.60/2.769,4.32/2.695,5.04/2.379}{
      \fill[ink] (\xx,\yy) circle (1.5pt);
    }

    \draw[very thick,rust]
      (0.72,2.821) -- (1.44,2.816) -- (2.16,2.801) -- (2.88,2.764)
      -- (3.60,2.639) -- (4.32,0.709) -- (5.04,0.192);
    \foreach \xx/\yy in {0.72/2.821,1.44/2.816,2.16/2.801,2.88/2.764,3.60/2.639,4.32/0.709,5.04/0.192}{
      \fill[rust] (\xx,\yy) circle (1.7pt);
    }
    \node[ink,anchor=west] at (0.65,3.06) {\footnotesize Unit steps ($h_i\equiv 1$)};
    \node[rust,anchor=west] at (4.36,0.92) {\footnotesize Silver $H_k$};
  \end{scope}
\end{tikzpicture}
\caption{Left: Radial cone $\mathcal C_r\subset S(q,r)$ in the proof of
Theorem~\ref{thm:speed-limit}; inward normal curvature of $S(q,r)$ forces
exponential tangential slope decay whenever $\norm{\grad f(x_0)}>L/\sqrt{\kappa}$.
Right: Exact distance $\log_{10} d_M(x_n,x_\star)$ ($n=2^k-1$) on
$f_0(x)=\ln\cosh d_M(x,x_\star)$ from $R_0=150$ ($\kappa=L=1$), showing the
ballistic transition of $H_k$ as $\rho^k$ crosses $R_0$.}\label{fig:hyperbolic}
\end{figure}

\begin{theorem}[Universal curvature speed limit]\label{thm:speed-limit}
Let $(M,g)$ be a Hadamard manifold of dimension $d\ge 2$ whose sectional
curvature satisfies $\secK(M)\le -\kappa<0$ on every $2$-plane. For every
$f\in\F_L(M)$,
\begin{equation}\label{eq:speed-limit}
  \sup_{x\in M}\norm{\grad f(x)}_x \;\le\; \frac{L}{\sqrt{\kappa}}.
\end{equation}
The constant $1$ in~\eqref{eq:speed-limit} is sharp: on hyperbolic space
$\Hyp^d(-\kappa)$ of constant sectional curvature $-\kappa$, equality holds at
every point for scaled Busemann functions $(L/\sqrt{\kappa})b_\xi(x)$ and holds
in the supremum for the coercive objective
\begin{equation}\label{eq:lncosh}
  f_0(x) \;=\; \frac{L}{\kappa}\ln\cosh\!\big(\sqrt{\kappa}\,d_M(x,x_\star)\big),
\end{equation}
which belongs to $\F_L(\Hyp^d(-\kappa))$ and has unique minimizer $x_\star$.
Moreover,~\eqref{eq:speed-limit} fails whenever $d=1$ or $(M,g)$ splits an
isometric Riemannian product factor $\R\times N$.
\end{theorem}
\begin{proof}
Rescaling $(g,f)$ to $(\tilde g,\tilde f)=(\kappa g,(\kappa/L)f)$ transforms
$\secK_{\tilde g}=\kappa^{-1}\secK_g\le -1$, $\tilde f\in\F_1(M,\tilde g)$, and
$\norm{\grad_{\tilde g}\tilde f}_{\tilde g}=(\sqrt{\kappa}/L)\norm{\grad_g f}_g$;
we may therefore assume $\kappa=1$ and $L=1$.

Suppose for contradiction that $G:=\norm{\grad f(x_0)}>1$ at some $x_0\in M$,
and choose $\varepsilon\in(0,(G-1)/2)$ so that $c_0:=(G-1)/2\le G-\varepsilon-1$
is strictly positive. Put $e_1:=\grad f(x_0)/G\in T_{x_0}M$ and step backward
one unit to the pole $q:=\exp_{x_0}(-e_1)$. Then $d_M(q,x_0)=1$, and the radial
geodesic $\gamma_{u_1}(\tau)=\exp_q(\tau u_1)$ ($u_1:=\Log_q(x_0)\in T_q M$)
passes through $\gamma_{u_1}(1)=x_0$ with velocity
$\dot\gamma_{u_1}(1)=e_1=\grad\rho_q(x_0)$, where $\rho_q(x):=d_M(x,q)$.

Let $S_q M=\{u\in T_q M:\norm{u}_q=1\}$ carry its standard round metric
$d_{S_q M}$. By continuity of $u\mapsto\ip{\grad f(\exp_q u)}{\grad\rho_q(\exp_q u)}$
at $u_1$ (where it equals $G$), there exists $\alpha_0\in(0,\pi/2)$ such that
$\ip{\grad f(\exp_q u)}{\grad\rho_q(\exp_q u)}\ge G-\varepsilon$ on the closed
spherical cap $\overline{\Sigma_{\alpha_0}}:=\{u\in S_q M:d_{S_q M}(u,u_1)\le\alpha_0\}$.
For every radius $r\ge 1$, define the cone slice
$\mathcal C_r:=\exp_q(r\Sigma_{\alpha_0})\subset S(q,r)$ (Figure~\ref{fig:hyperbolic},
left). Along each radial geodesic $\gamma_u(\tau)=\exp_q(\tau u)$
($u\in\overline{\Sigma_{\alpha_0}}$), geodesic convexity of $f$ ensures that the
radial slope $(f\circ\gamma_u)'(\tau)=\ip{\grad f(\gamma_u(\tau))}{\grad\rho_q(\gamma_u(\tau))}$
is nondecreasing in $\tau\ge 1$, whence
\begin{equation}\label{eq:cone-slope}
  \ip{\grad f(z)}{\grad\rho_q(z)} \;\ge\; G-\varepsilon
  \qquad \forall z\in\overline{\mathcal C_r},\;\;\forall r\ge 1.
\end{equation}

Because $d\ge 2$ and $\exp_q$ is a global diffeomorphism, the distance sphere
$S(q,r)$ with its induced Riemannian metric is a compact, smooth, boundaryless
manifold of dimension $d-1\ge 1$, hence geodesically complete. Fix $r>1$, put
$z_r:=\exp_q(r u_1)\in\mathcal C_r$, choose any unit vector tangent to $S(q,r)$
at $z_r$, and let $\sigma_r\colon\R\to S(q,r)$ be the unit-speed intrinsic
geodesic of $S(q,r)$ with $\sigma_r(0)=z_r$ in that direction. By
Lemma~\ref{lem:wronskian}, any piecewise-$C^1$ curve $c(t)=\exp_q(r u(t))$
($t\in[0,1]$) in $S(q,r)$ joining $z_r$ to
$\partial\mathcal C_r=\exp_q(r\,\partial\Sigma_{\alpha_0})$ has length at least
\[
  \int_0^1 \norm{d(\exp_q)_{r u(t)}\big(r\dot u(t)\big)}\,dt
  \;\ge\; \sinh r \int_0^1 \norm{\dot u(t)}_q\,dt
  \;\ge\; \alpha_0\sinh r \;=:\; \ell_r.
\]
Since intrinsic distance along $\sigma_r$ from $z_r$ to $\sigma_r(s)$ is at most
$|s|$, the entire segment $\sigma_r([-\ell_r,\ell_r])$ lies inside
$\overline{\mathcal C_r}$. Moreover, as an intrinsic geodesic of the level
hypersurface $\rho_q^{-1}(r)$, $\sigma_r$ has ambient acceleration purely normal
to $S(q,r)$; differentiating $\rho_q(\sigma_r(s))\equiv r$ twice gives
\[
  \nabla_{\dot\sigma_r}\dot\sigma_r(s)
  \;=\; -\Hess\rho_q\big(\dot\sigma_r(s),\dot\sigma_r(s)\big)\,\grad\rho_q\big(\sigma_r(s)\big).
\]

Now examine $h_r(s):=f(\sigma_r(s))$ on $[-\ell_r,\ell_r]$. By~\eqref{eq:grad-lip},
$h_r'(s)=\ip{\grad f(\sigma_r(s))}{\dot\sigma_r(s)}$ is Lipschitz on
$[-\ell_r,\ell_r]$. At any $s\in(-\ell_r,\ell_r)$, put $p:=\sigma_r(s)$ and
$v:=\dot\sigma_r(s)$, and compare $\sigma_r(s+\eta)$ with the ambient geodesic
$\gamma(\eta):=\exp_p(\eta v)$ as $\eta\downarrow 0$. In normal coordinates at
$p$, $\Log_p(\sigma_r(s+\eta))=\eta v+\frac{1}{2}\eta^2\nabla_{\dot\sigma_r}\dot\sigma_r(s)+O(\eta^3)$,
so $d_M(\sigma_r(s+\eta),\gamma(\eta))=O(\eta^2)$ and
\[
  \Gamma_{\sigma_r(s+\eta)\to p}\dot\sigma_r(s+\eta)
  \;=\; \Gamma_{\gamma(\eta)\to p}\dot\gamma(\eta)
        + \eta\,\nabla_{\dot\sigma_r}\dot\sigma_r(s) + O(\eta^2).
\]
Combining $1$-Lipschitzness of $\grad f$ between $\sigma_r(s+\eta)$ and
$\gamma(\eta)$, ambient $1$-smoothness $(f\circ\gamma)'(\eta)-(f\circ\gamma)'(0)\le\eta$,
Lemma~\ref{lem:wronskian}, and~\eqref{eq:cone-slope} yields
\begin{align*}
  \limsup_{\eta\downarrow 0}\frac{h_r'(s+\eta)-h_r'(s)}{\eta}
  &\;\le\; \limsup_{\eta\downarrow 0}\frac{(f\circ\gamma)'(\eta)-(f\circ\gamma)'(0)}{\eta}
           + \ip{\grad f(p)}{\nabla_{\dot\sigma_r}\dot\sigma_r(s)}\\
  &\;\le\; 1 - \Hess\rho_q(v,v)\ip{\grad f(p)}{\grad\rho_q(p)}\\
  &\;\le\; 1 - (G-\varepsilon)\coth r
   \;<\; -c_0,
\end{align*}
since $\coth r>1$. Integrating over $[-\ell_r,\ell_r]$ gives
$h_r'(\ell_r)-h_r'(-\ell_r)\le -2c_0\alpha_0\sinh r$. Conversely,
$1$-Lipschitzness of $\grad f$ along the radial geodesics of length $r$ from $q$
to $\sigma_r(\pm\ell_r)\in S(q,r)$ bounds
$|h_r'(\pm\ell_r)|\le\norm{\grad f(\sigma_r(\pm\ell_r))}\le\norm{\grad f(q)}+r$,
forcing $c_0\alpha_0\sinh r\le\norm{\grad f(q)}+r$ for all $r>1$, a
contradiction as $r\to\infty$. This proves~\eqref{eq:speed-limit}.

Sharpness on $\Hyp^d(-\kappa)$ and product-splitting failure are immediate (and
detailed further in Example~\ref{ex:busemann-spd} below): in the Minkowski
hyperboloid model $\{x\in\R^{1,d}:\ip{x}{x}_M=-\kappa^{-1},\,x_0>0\}$,
$b_\xi(x)=\kappa^{-1/2}\ln(-\sqrt{\kappa}\ip{x}{\xi}_M)$ ($\ip{\xi}{\xi}_M=0$,
$\xi_0>0$) has $\norm{\grad b_\xi}\equiv 1$ and
$\Hess b_\xi=\sqrt{\kappa}(g-db_\xi\otimes db_\xi)\in[0,\sqrt{\kappa}g]$, while
$f_0$ in~\eqref{eq:lncosh} is smooth (since $\ln\cosh(\sqrt{u})$ is entire in
$u\ge 0$) with radial Hessian $L\sech^2(\sqrt{\kappa}\,r)\in(0,L]$, transverse
Hessian $(L/\sqrt{\kappa})\tanh(\sqrt{\kappa}\,r)\cdot\sqrt{\kappa}\coth(\sqrt{\kappa}\,r)\equiv L$,
and $\sup_x\norm{\grad f_0(x)}=L/\sqrt{\kappa}$. If $d=1$ or $M=\R\times N$,
$f(t,y)=\frac{L}{2}t^2\in\F_L(M)$ has $\secK(\partial_t\wedge v)=0$ and
unbounded gradient $\norm{\grad f(t,y)}=L|t|$.
\end{proof}

\begin{example}[Horospherical losses, non-simply-connected covers, and $\SPD_m$ cones]\label{ex:busemann-spd}
Theorem~\ref{thm:speed-limit} illuminates three practical settings in manifold
optimization:
\begin{enumerate}
\item \emph{Hyperbolic classification and regularized losses.} In hyperbolic
representation learning on $\Hyp^d(-\kappa)$ ($d\ge 2$), soft-margin Busemann
losses $\ell(x)=\beta^{-1}\ln(1+\exp(\beta\sqrt{\kappa}\,b_\xi(x)))$ ($\beta>0$)
satisfy $\Hess\ell = \kappa\sigma(1-\sigma)\beta\,db_\xi\otimes db_\xi
+ \kappa\sigma(g-db_\xi\otimes db_\xi)$ where $\sigma=(1+e^{-\beta\sqrt{\kappa}b_\xi})^{-1}\in(0,1)$,
so $\ell\in\F_L(\Hyp^d(-\kappa))$ with $L=\kappa\max\{1,\beta/4\}$ and
$\sup\norm{\grad\ell}=\sqrt{\kappa}\le L/\sqrt{\kappa}$ (attaining equality for
all $\beta\le 4$). Likewise, adding $(L/\kappa)\ln\cosh(\sqrt{\kappa}\,d_M(x,x_\star))$
yields coerced objectives achieving~\eqref{eq:speed-limit} asymptotically.
\item \emph{Non-simply-connected negatively curved manifolds.} If $(M,g)$ is any
complete (not necessarily simply connected) Riemannian manifold of dimension
$d\ge 2$ with $\secK(M)\le -\kappa<0$ and $f\colon M\to\R$ is convex and
$L$-smooth along \emph{all} geodesics of $M$, pulling $f$ back to the universal
Riemannian cover $\pi\colon\tilde M\to M$ produces $\tilde f=f\circ\pi\in\F_L(\tilde M)$
on the Hadamard manifold $\tilde M$ without altering $\norm{\grad f}$, so
$\sup_M\norm{\grad f}\le L/\sqrt{\kappa}$ continues to hold.
\item \emph{Higher-rank symmetric spaces ($\SPD_m$).} Endow the positive-definite
cone $\SPD_m=\{X\in\R^{m\times m}:X=X^\top\succ 0\}$ ($m\ge 2$) with the
affine-invariant metric $\ip{U}{W}_X=\tr(X^{-1}UX^{-1}W)$. Although $\SPD_m$ is
a Hadamard manifold with $\secK(\SPD_m)\in[-1/2,0]$, it splits isometrically as
a product $\R\times(\mathrm{SL}_m(\R)/\mathrm{SO}(m))$ along the trace-log
determinant coordinate $t(X)=m^{-1/2}\ln\det X$ ($\norm{\grad t(X)}_X\equiv 1$,
$\Hess t(X)\equiv 0$). Consequently, the objective
$f(X)=\frac{L}{2m}(\ln\det X)^2\in\F_L(\SPD_m)$ has unbounded gradient
$\norm{\grad f(X)}_X=(L/\sqrt{m})|\ln\det X|\to\infty$, showing that strict
negativity $\secK\le -\kappa<0$ on \emph{every} $2$-plane in
Theorem~\ref{thm:speed-limit} cannot be weakened to nonpositive curvature with
strictly negative directions.
\end{enumerate}
\end{example}

\subsection{Hyperbolic Lyapunov monotonicity, unit-step rate, and ballistic transit}\label{sec:lyapunov}

Why do classical Hadamard analyses~\cite{ZS1} shrink step sizes by
$\zeta_\kappa(R_0)^{-1}$? Applying Toponogov's hinge bound to the \emph{squared}
distance $d_M(x^+,x_\star)^2$ expands $\cosh(\sqrt{\kappa}\,r^+)$ at second
order and inflates the quadratic gradient term $\sq{\grad f(x)}$ by
$\zeta_\kappa(r)=\sqrt{\kappa}\,r\coth(\sqrt{\kappa}\,r)$. By contrast, in
hyperbolic trigonometry $\cosh(\hat r+B)$ grows exponentially at large $\hat r$,
so taking the \emph{unsquared} distance $d_M(x^+,x_\star)$ converts
multiplicative $\cosh(\hat s)$ spreading into an additive shift
$\kappa^{-1/2}\ln\cosh(\hat s)\le\frac{\sqrt{\kappa}}{2}\hat s^2/\kappa$, matching
the unit-step objective drop~\eqref{eq:unit-descent} with zero curvature
inflation.

\begin{theorem}[Hyperbolic Lyapunov monotonicity and radial ballistic transit]\label{thm:lyapunov}
Let $(M,g)$ be a Hadamard manifold satisfying $-\kappa\le\secK(M)\le 0$ with
$\kappa>0$. Then the following statements hold:
\begin{enumerate}
\item[\textup{(i)}] For any $f\in\F_L(M)$ with a minimizer $x_\star$ and any
$x\in M$, the unit-step geodesic iterate $x^+=\exp_x(-(1/L)\grad f(x))$ satisfies
\begin{equation}\label{eq:one-step-hyp}
\begin{aligned}
  d_M(x^+,x_\star)
  &\;\le\; d_M(x,x_\star)
           + \kappa^{-1/2}\ln\cosh\!\left(\frac{\sqrt{\kappa}}{L}\norm{\grad f(x)}_x\right)\\
  &\;\le\; d_M(x,x_\star) + \frac{\sqrt{\kappa}}{2L^2}\sq{\grad f(x)}_x.
\end{aligned}
\end{equation}
Consequently, the parameter-free linear-in-distance potential
\begin{equation}\label{eq:phi-lyap}
  \Phi_\kappa(x) \;:=\; d_M(x,x_\star) + \frac{\sqrt{\kappa}}{L}\big(f(x)-f(x_\star)\big)
\end{equation}
is monotonically nonincreasing along unit-step RGD ($h_i\equiv 1$,
$\Retr_x=\exp_x$), and strictly decreasing whenever $\grad f(x_{i-1})\ne 0$.
\item[\textup{(ii)}] On $(M,g)$, the radial log-cosh objective $f_0$
in~\eqref{eq:lncosh} belongs to $\F_L(M)$. Starting from
$d_M(x_0,x_\star)=R_0>\kappa^{-1/2}$ under $\Retr_x=\exp_x$, any constant-step
schedule $h_i\equiv\bar h>0$ requires
$n>(\sqrt{\kappa}\,R_0-1)/\bar h=\Omega(\sqrt{\kappa}\,R_0/\bar h)$ steps to
reach $d_M(x_n,x_\star)\le\kappa^{-1/2}$. By contrast, the unmodified Silver
schedule $H_k$ of length $n=2^k-1$ keeps $d_M(x_i,x_\star)\le R_0$ for all
$0\le i\le n$ and achieves $d_M(x_n,x_\star)\le\kappa^{-1/2}$ whenever
$\rho^k\ge \frac{4}{3}\sqrt{\kappa}\,R_0$---requiring only
$n=\Theta((\sqrt{\kappa}\,R_0)^\nu)$ steps---while any Silver schedule reaching
$d_M(x_n,x_\star)\le\kappa^{-1/2}$ must satisfy $n\ge (\sqrt{\kappa}\,R_0)^\nu-1$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Set $r:=d_M(x,x_\star)$ and $s:=\norm{\grad f(x)}_x/L$. If $r=0$ or $s=0$,
then $x^+=x$ and~\eqref{eq:one-step-hyp} holds with equality. Suppose $r>0$ and
$s>0$. By~\eqref{eq:unit-descent} and $f(x^+)\ge f(x_\star)$, we have
$f(x)-f(x_\star)\ge\frac{L}{2}s^2$. Let $\theta\in[0,\pi]$ be the hinge angle at
$x$ between $\Log_x(x_\star)$ (length $r$) and $-(1/L)\grad f(x)$ (length $s$).
Geodesic convexity~\eqref{eq:smooth-gconv} gives
\[
  L r s\cos\theta
  \;=\; \ip{-\grad f(x)}{\Log_x(x_\star)}_x
  \;\ge\; f(x)-f(x_\star)
  \;\ge\; \frac{L}{2}s^2,
\]
whence $\cos\theta\ge s/(2r)=\hat s/(2\hat r)$, where $\hat r:=\sqrt{\kappa}\,r$,
$\hat s:=\sqrt{\kappa}\,s$, and $\hat r^+:=\sqrt{\kappa}\,d_M(x^+,x_\star)$.
Applying Lemma~\ref{lem:toponogov}(i) gives
$\cosh\hat r^+\le\cosh\hat r\cosh\hat s-\sinh\hat r\sinh\hat s\cos\theta$. Put
$B:=\ln\cosh\hat s$, so $\cosh B=\frac{1}{2}(\cosh\hat s+\sech\hat s)$ and
$\sinh B=\frac{1}{2}(\cosh\hat s-\sech\hat s)$. Direct expansion yields the
exact hyperbolic identity
\begin{equation}\label{eq:hyp-identity}
  \cosh(\hat r+B) - \big(\cosh\hat r\cosh\hat s - \sinh\hat r\sinh\hat s\cos\theta\big)
  \;=\; \frac{\sinh\hat s}{2e^{\hat r}}\Big((e^{2\hat r}-1)\cos\theta - \tanh\hat s\Big).
\end{equation}
Because $e^{2\hat r}-1>2\hat r$ for $\hat r>0$ and $\cos\theta\ge\hat s/(2\hat r)$,
we have $(e^{2\hat r}-1)\cos\theta>\hat s>\tanh\hat s$, so the right-hand side
of~\eqref{eq:hyp-identity} is strictly positive. Thus $\hat r^+<\hat r+B$, and
$B=\int_0^{\hat s}\tanh u\,du<\frac{1}{2}\hat s^2$ yields both strict
inequalities in~\eqref{eq:one-step-hyp}. Adding
$\frac{\sqrt{\kappa}}{L}(f(x^+)-f(x_\star))\le\frac{\sqrt{\kappa}}{L}(f(x)-f(x_\star))
-\frac{\sqrt{\kappa}}{2L^2}\sq{\grad f(x)}_x$ from~\eqref{eq:unit-descent}
gives $\Phi_\kappa(x^+)<\Phi_\kappa(x)$ whenever $s>0$.

(ii) Under $-\kappa\le\secK(M)\le 0$, Lemma~\ref{lem:toponogov}(ii) shows that
$f_0$ in~\eqref{eq:lncosh} has radial Hessian $L\sech^2(\sqrt{\kappa}\,r)\in(0,L]$
and transverse Hessian bounded between $0$ and
$(L/\sqrt{\kappa})\tanh(\sqrt{\kappa}\,r)\cdot\sqrt{\kappa}\coth(\sqrt{\kappa}\,r)=L$,
so $f_0\in\F_L(M)$. Along the complete radial geodesic
$\gamma(\tau)=\exp_{x_\star}(\tau u_0)$ through $x_0=\gamma(R_0)$,
$\grad f_0(\gamma(\tau))=(L/\sqrt{\kappa})\tanh(\sqrt{\kappa}\,\tau)\dot\gamma(\tau)$
is tangent to $\gamma$, so geodesic RGD reduces to one-dimensional Euclidean
gradient descent
\[
  \tau_i \;=\; \tau_{i-1} - \frac{h_i}{\sqrt{\kappa}}\tanh\!\big(\sqrt{\kappa}\,\tau_{i-1}\big)
  \qquad\text{on}\quad
  g(\tau) \;:=\; \frac{L}{\kappa}\ln\cosh\!\big(\sqrt{\kappa}\,\tau\big)\in\F_L(\R).
\]
Rescale $\hat\tau_i:=\sqrt{\kappa}\,\tau_i$. Since $|\tanh u|<1$ for all
$u\in\R$, every step moves by strictly less than $h_i$, so
$\hat\tau_n>\sqrt{\kappa}\,R_0-\sum_{i=1}^n h_i$. Reaching $\hat\tau_n\le 1$
therefore forces $n>(\sqrt{\kappa}\,R_0-1)/\bar h$ when $h_i\equiv\bar h$, and
forces $\rho^k-1=\sum_{i=1}^{2^k-1}h_i>\sqrt{\kappa}\,R_0-1$ (i.e.,
$n=2^k-1>(\sqrt{\kappa}\,R_0)^\nu-1$) under $H_k$. Furthermore,
Lemma~\ref{lem:prefix} (proved in Section~\ref{sec:accel} for all
$g\in\F_L(\R^d)$) guarantees $|\hat\tau_i|\le\sqrt{\kappa}\,R_0$ for all
$0\le i\le 2^k-1$.

For the matching upper bound under $H_k$, let $S_k\colon\R\to\R$ be the block
map of $H_k$ on $\ln\cosh u$, so $S_{k+1}(y)=S_k(u-m_k\tanh u)$ with $u=S_k(y)$
and $m_k:=1+\rho^{k-1}$. Splitting into $|u|\le A$ and $|u|>A$ for any $A,m>0$
gives
\begin{equation}\label{eq:1d-step}
  |u - m\tanh u| \;\le\; \max\big\{m,\,A,\,|u|-m\tanh A\big\}.
\end{equation}
We verify by induction on $k\ge 1$ that
$\sup_{|y|\le\frac{3}{4}\rho^k}|S_k(y)|\le 1$. By oddness, restrict to
$y\in[0,\frac{3}{4}\rho^k]$. Direct calculus gives
$\sup_{[0,3\rho/4]}|S_1(y)|<0.48\le 1$ and
$\sup_{[0,3\rho^2/4]}|S_2(y)|<0.16\le 1$. Assuming the bound holds at level
$k\ge 2$ ($\rho^k>5.828$), fix $y\in[0,\frac{3}{4}\rho^{k+1}]$ and set
$u=S_k(y)$ and $v=u-m_k\tanh u$. If $y\le\rho^k+1$, prefix non-expansiveness
gives $|u|\le\rho^k+1$; if $\rho^k+1<y\le\frac{3}{4}\rho^{k+1}$, all iterates
within the first $H_k$ exceed $y-(\rho^k-1)>2$, so $\tanh(\cdot)>\tanh 2$
throughout $H_k$ and $2<u\le\frac{3}{4}\rho^{k+1}-(\rho^k-1)\tanh 2$.
Applying~\eqref{eq:1d-step} with $A=2$ ($\tanh 2>0.964$) gives
$m_k\le(2-\sqrt{2})\rho^k<\frac{3}{4}\rho^k$, $2<\frac{3}{4}\rho^k$,
$(\rho^k+1)-m_k\tanh 2<0.61\rho^k$, and
$\frac{3}{4}\rho^{k+1}-(\rho^k+\rho^{k-1})\tanh 2<0.45\rho^k$. Hence
$|v|\le\frac{3}{4}\rho^k$ in all cases, so $|S_{k+1}(y)|=|S_k(v)|\le 1$.
Figure~\ref{fig:hyperbolic} (right) illustrates this ballistic transition at
$R_0=150$.
\end{proof}

Combining Theorem~\ref{thm:speed-limit} with Theorem~\ref{thm:lyapunov}(i)
yields a striking consequence for unmodified unit-step RGD ($h_i\equiv 1$): on
any pinched negatively curved Hadamard manifold, parameter-free unit steps keep
iterates linearly confined in $R_0$ and converge globally at $O(L R_0^2/n)$
\emph{without} the $\zeta_\kappa(R_0)$ curvature penalty of~\cite{ZS1}.

\begin{corollary}[Parameter-free iterate confinement and $\zeta_\kappa$-free unit-step rate]\label{cor:unit-rate}
Let $(M,g)$ be a Hadamard manifold with $-\kappa_2\le\secK(M)\le 0$ ($\kappa_2>0$),
and let $f\in\F_L(M)$ attain a minimum at $x_\star$. Along parameter-free
unit-step RGD $x_i=\exp_{x_{i-1}}(-(1/L)\grad f(x_{i-1}))$ from $x_0\in M$ with
$R_0:=d_M(x_0,x_\star)$ and $D_0:=\Phi_{\kappa_2}(x_0)$, every iterate $i\ge 0$
and horizon $n\ge 1$ satisfy
\begin{equation}\label{eq:unit-gen-had}
  d_M(x_i,x_\star) \;\le\; D_0 \;\le\; R_0 + \frac{1}{2}\sqrt{\kappa_2}\,R_0^2,
  \qquad
  f(x_n)-f(x_\star) \;\le\; \frac{2L D_0^2}{n+4}.
\end{equation}
If in addition $d\ge 2$ and $-\kappa_2\le\secK(M)\le -\kappa_1<0$, then
$D_0\le(1+\sqrt{\kappa_2/\kappa_1})R_0$, so for all $i\ge 0$ and $n\ge 1$,
\begin{equation}\label{eq:unit-pinched}
  d_M(x_i,x_\star) \;\le\; \left(1+\sqrt{\frac{\kappa_2}{\kappa_1}}\right)R_0,
  \qquad
  f(x_n)-f(x_\star)
  \;\le\; \frac{2\big(1+\sqrt{\kappa_2/\kappa_1}\big)^2 L R_0^2}{n+4};
\end{equation}
in particular, on $\Hyp^d(-\kappa)$ ($\kappa_1=\kappa_2=\kappa$),
$d_M(x_i,x_\star)\le 2R_0$ and $f(x_n)-f(x_\star)\le 8L R_0^2/(n+4)$.
\end{corollary}
\begin{proof}
Since $f(x_i)\ge f(x_\star)$, Theorem~\ref{thm:lyapunov}(i) gives
$d_M(x_i,x_\star)\le\Phi_{\kappa_2}(x_i)\le\Phi_{\kappa_2}(x_0)=D_0$ for all
$i\ge 0$, and~\eqref{eq:smooth-gconv} at $x_\star$ gives
$f(x_0)-f(x_\star)\le\frac{L}{2}R_0^2$, proving the first bound
in~\eqref{eq:unit-gen-had}. Put $\Delta_i:=f(x_i)-f(x_\star)\ge 0$. If
$\Delta_n=0$, the rate bound is immediate; otherwise
$\Delta_0\ge\Delta_1\ge\cdots\ge\Delta_n>0$. By geodesic convexity at $x_{i-1}$,
\begin{align*}
  0 \;<\; \Delta_{i-1}
  &\;\le\; \ip{-\grad f(x_{i-1})}{\Log_{x_{i-1}}(x_\star)}_{x_{i-1}}\\
  &\;\le\; \norm{\grad f(x_{i-1})}\,d_M(x_{i-1},x_\star)
   \;\le\; D_0\norm{\grad f(x_{i-1})}.
\end{align*}
Substituting $\sq{\grad f(x_{i-1})}\ge\Delta_{i-1}^2/D_0^2$ into the unit-step
descent bound~\eqref{eq:unit-descent} yields
$\Delta_{i-1}-\Delta_i\ge\Delta_{i-1}^2/(2L D_0^2)$, so
\[
  \frac{1}{\Delta_i}-\frac{1}{\Delta_{i-1}}
  \;=\; \frac{\Delta_{i-1}-\Delta_i}{\Delta_i\Delta_{i-1}}
  \;\ge\; \frac{\Delta_{i-1}-\Delta_i}{\Delta_{i-1}^2}
  \;\ge\; \frac{1}{2L D_0^2}.
\]
Summing over $i=1,\dots,n$ and using $1/\Delta_0\ge 2/(L R_0^2)\ge 2/(L D_0^2)$
gives $1/\Delta_n\ge(n+4)/(2L D_0^2)$, proving~\eqref{eq:unit-gen-had}. Under
$-\kappa_2\le\secK(M)\le -\kappa_1<0$ ($d\ge 2$), Theorem~\ref{thm:speed-limit}
bounds $\sup_M\norm{\grad f}\le L/\sqrt{\kappa_1}$; integrating along the
minimizing geodesic from $x_\star$ to $x_0$ gives
$f(x_0)-f(x_\star)\le(L/\sqrt{\kappa_1})R_0$, so
$D_0=R_0+\frac{\sqrt{\kappa_2}}{L}(f(x_0)-f(x_\star))\le(1+\sqrt{\kappa_2/\kappa_1})R_0$,
which yields~\eqref{eq:unit-pinched}.
\end{proof}

\section{Retraction Aberrations, Metric Dichotomy, and Taylor-Jet Renormalization}\label{sec:retractions}

Under constant short step sizes $h\in(0,2)$, the linear normal-coordinate step
multiplier near a nondegenerate minimizer $x_\star$ satisfies $|1-h|<1$, so
quadratic retraction errors $O(h^2\sq{y})$ remain uniformly dominated by linear
contraction on a fixed neighborhood of $x_\star$. Under the Silver recursion
$H_k=(H_{k-1},1+\rho^{k-2},H_{k-1})$, however, the central step size
$h_{\mathrm{mid},k}=1+\rho^{k-2}$ grows exponentially with the block depth~$k$.
As seen in Example~\ref{ex:low-silver}, first-order stability at the midpoint
relies on exact linear cancellation $(1+\rho^{k-2})(-\rho^{-(k-1)})=-\rho^{-1}$;
for nonlinear terms of homogeneity $q\ge 2$, the midpoint step multiplies
aberrations by $(1+\rho^{k-2})^q\asymp\rho^{qk}$, competing directly against the
prior sub-block contraction $\rho^{-qk}$ and generating a nontrivial algebraic
renormalization of the Taylor jet at~$x_\star$.

\subsection{Metric-dependent retraction aberrations on the Stiefel manifold}\label{sec:stiefel-aberr}

Before deriving the general Silver Taylor-jet recursion, we compute the
covariant aberration tensor $\mathfrak{a}_2$ explicitly for the two workhorse
retractions on the Stiefel manifold $\St(m,r)$ ($1\le r\le m$): the \emph{QR
retraction} (taking the orthogonal factor of $X+V=QR$ with upper-triangular $R$
having positive diagonal) and the \emph{Polar retraction},
\begin{equation}\label{eq:qr-polar-def}
  \Retr^{\mathrm{QR}}_X(V) \;:=\; \qf(X+V),
  \qquad
  \Retr^{\mathrm{Pol}}_X(V) \;:=\; (X+V)(I_r+V^\top V)^{-1/2}.
\end{equation}
For any symmetric matrix $M\in\R^{r\times r}$, define its skew-symmetrized
lower-minus-upper triangle $\skewtri(M)\in\R^{r\times r}$ by
\begin{equation}\label{eq:skewtri}
  \big(\skewtri(M)\big)_{ij} \;:=\;
  \begin{cases}
    M_{ij} & \text{if } i>j,\\
    0 & \text{if } i=j,\\
    -M_{ij} & \text{if } i<j.
  \end{cases}
\end{equation}

\begin{proposition}[Stiefel retraction aberrations under Euclidean and canonical metrics]\label{prop:stiefel}
Let $X\in\St(m,r)$ and $V\in T_X\St(m,r)$. The covariant aberrations
(Definition~\ref{def:aberration}) of $\Retr^{\mathrm{QR}}$ and
$\Retr^{\mathrm{Pol}}$ satisfy:
\begin{enumerate}
\item[\textup{(i)}] Under the Euclidean embedded metric $g_{\mathrm{E}}$
in~\eqref{eq:stiefel-metrics},
\begin{equation}\label{eq:stiefel-euc}
  \mathfrak{a}_2^{\mathrm{QR},\mathrm{E}}(X)[V,V] \;=\; X\,\skewtri(V^\top V),
  \qquad
  \mathfrak{a}_2^{\mathrm{Polar},\mathrm{E}}(X)[V,V] \;=\; 0.
\end{equation}
Consequently, $\mathfrak{a}_2^{\mathrm{QR},\mathrm{E}}\equiv 0$ holds if and
only if $r=1$ (the unit sphere $\Sph^{m-1}$) or $m=r=2$, whereas for every
$2\le r\le m$ with $(m,r)\ne(2,2)$, $\Retr^{\mathrm{QR}}$ is strictly
first-order under $g_{\mathrm{E}}$. On $\Sph^{m-1}$ ($r=1$),
$\Retr^{\mathrm{QR}}_x(v)=\Retr^{\mathrm{Pol}}_x(v)=(x+v)/\sqrt{1+\sq{v}}$ is
second-order with third-order aberration $\mathfrak{a}_3(x)[v,v,v]=-2\sq{v}v$.
\item[\textup{(ii)}] Under the canonical metric $g_{\mathrm{c}}$
in~\eqref{eq:stiefel-metrics},
\begin{align}
  \mathfrak{a}_2^{\mathrm{QR},\mathrm{c}}(X)[V,V]
  &\;=\; X\,\skewtri(V^\top V) - (I_m-XX^\top)V(X^\top V),\label{eq:stiefel-can}\\
  \mathfrak{a}_2^{\mathrm{Polar},\mathrm{c}}(X)[V,V]
  &\;=\; -(I_m-XX^\top)V(X^\top V).\label{eq:polar-can}
\end{align}
In particular, whenever $1<r<m$, the Polar retraction is second-order under
$g_{\mathrm{E}}$ yet strictly first-order under $g_{\mathrm{c}}$.
\end{enumerate}
\end{proposition}

The complete matrix-perturbation proof of Proposition~\ref{prop:stiefel} is
given in Appendix~\ref{app:stiefel-prop}. Its geometric mechanism is transparent
from Lemma~\ref{lem:stiefel-acc}: decomposing any tangent vector
$V=XA+B\in T_X\St(m,r)$ into its vertical column-space rotation $XA$
($A=X^\top V=-A^\top$) and horizontal complement $B=(I_m-XX^\top)V$, the Polar
factor $(I_r+t^2 V^\top V)^{-1/2}=I_r-\frac{1}{2}t^2 V^\top V+O(t^4)$ generates
purely normal ambient acceleration $\ddot\gamma_{\mathrm{Pol}}(0)=-X(V^\top V)$,
whose Euclidean tangent projection $P_{T_X}$ vanishes. By contrast, Gram--Schmidt
triangularization in QR introduces an asymmetric column-ordering torque
$X\skewtri(V^\top V)\in T_X\St(m,r)$, while switching from $g_{\mathrm{E}}$ to
$g_{\mathrm{c}}$ shifts every retraction's Levi-Civita acceleration by the
horizontal-vertical Christoffel cross-term $-BA=-(I_m-XX^\top)V(X^\top V)$.

\begin{example}[Dimension dichotomy across spheres, orthogonal groups, and tall frames]\label{ex:stiefel-metrics}
Proposition~\ref{prop:stiefel} reveals four distinct geometric regimes across
$(m,r)$:
\begin{itemize}
\item \emph{Unit spheres ($r=1$, $\Sph^{m-1}$):} Both $\skewtri(V^\top V)$
($1\times 1$ zero) and $X^\top V$ ($1\times 1$ skew, hence zero) vanish, so
$g_{\mathrm{E}}=g_{\mathrm{c}}$ and QR and Polar coincide as a second-order
retraction with radial cubic lag $\mathfrak{a}_3(x)[v,v,v]=-2\sq{v}v$.
\item \emph{Planar rotations ($m=r=2$, $\mathrm{O}(2)$):} Every tangent vector
has $V=XA$ with $A=\bigl(\begin{smallmatrix}0&-\theta\\\theta&0\end{smallmatrix}\bigr)$,
so $B=0$ and $V^\top V=\theta^2 I_2$ is diagonal; hence both QR and Polar are
second-order under both metrics.
\item \emph{Full orthogonal groups ($m=r\ge 3$, $\mathrm{O}(m)$):} The
horizontal space vanishes ($I_m-XX^\top=0$, so $g_{\mathrm{c}}=\frac{1}{2}g_{\mathrm{E}}$
share the exact same Levi-Civita connection). Here Polar is second-order under
both metrics, whereas QR has nonzero vertical torque $X\skewtri(A^\top A)\ne 0$
(e.g., $A=e_1e_2^\top-e_2e_1^\top+e_1e_3^\top-e_3e_1^\top$ gives
$(A^\top A)_{32}=1$).
\item \emph{Rectangular Stiefel frames ($1<r<m$):} Both $A=X^\top V$ and
$B=(I_m-XX^\top)V$ are active. Taking $A=e_1e_2^\top-e_2e_1^\top$ and
$B=e_{r+1}e_1^\top$ yields $\mathfrak{a}_2^{\mathrm{Polar},\mathrm{c}}(X)[V,V]
=-BA=-e_{r+1}e_2^\top\ne 0$. Thus under the canonical metric $g_{\mathrm{c}}$,
neither QR nor Polar is second-order; achieving $\mathfrak{a}_2^{\mathrm{c}}\equiv 0$
requires true canonical geodesics (or Cayley/Pad\'e approximations matched to
the canonical connection~\cite{EAS}).
\end{itemize}
\end{example}

\subsection{Fixed-level Taylor-coefficient renormalization under Silver schedules}\label{sec:jet-rg}

We now determine how first- and second-order retraction aberrations transform
under the recursive composition of $H_k$ in normal coordinates centered at a
local minimizer $x_\star$. Let $T_h(y):=\Log_{x_\star}(\Retr_{\exp_{x_\star}(y)}(-(h/L)\grad f(\exp_{x_\star}(y))))$
denote the one-step normal-coordinate map near $0\in T_{x_\star}M$. Under the
Silver recursion~\eqref{eq:silver-def}, let $F_k\colon T_{x_\star}M\to T_{x_\star}M$
denote the $k$-th Silver block map and let $M_k$ ($k\ge 2$, with $M_1:=F_1$)
denote the midpoint map immediately following the central step $1+\rho^{k-2}$:
\begin{equation}\label{eq:Fk-Mk-def}
  F_0(y) \;=\; y,
  \qquad
  M_k \;:=\; T_{1+\rho^{k-2}}\circ F_{k-1},
  \qquad
  F_k \;=\; F_{k-1}\circ M_k \;=\; F_{k-1}\circ T_{1+\rho^{k-2}}\circ F_{k-1}.
\end{equation}
In~\eqref{eq:jet-quad} and~\eqref{eq:jet-cub} below, the asymptotic remainders
$O_k(\varepsilon^3)$ and $O_k(\varepsilon^4)$ are taken as $\varepsilon\downarrow 0$
at each \emph{fixed} block level~$k$ (so their implied constants may depend on~$k$).

\begin{theorem}[Taylor-coefficient renormalization of retraction orders]\label{thm:rg}
Let $f\in C^4(M)$ have a local minimizer $x_\star$ satisfying
$\Hess f(x_\star)=L\,I_{T_{x_\star}M}$ and $\nabla\Hess f(x_\star)=0$. Define
$q_0(u):=\frac{1}{2}\mathfrak{a}_2(x_\star)[u,u]$ and, when
$\mathfrak{a}_2\equiv 0$, $r_0(u):=-\frac{1}{6}\mathfrak{a}_3(x_\star)[u,u,u]$.
Then the normal-coordinate block and midpoint maps~\eqref{eq:Fk-Mk-def} satisfy:
\begin{enumerate}
\item[\textup{(i)}] \emph{(First-order retractions.)} For each fixed $k\ge 1$
and $u\in T_{x_\star}M$, as $\varepsilon\downarrow 0$,
\begin{equation}\label{eq:jet-quad}
  F_k(\varepsilon u) \;=\; -\rho^{-k}\varepsilon u + \varepsilon^2 c_k\,q_0(u) + O_k(\varepsilon^3),
  \qquad
  M_k(\varepsilon u) \;=\; \rho^{-1}\varepsilon u + \varepsilon^2 m_k^{(2)}\,q_0(u) + O_k(\varepsilon^3),
\end{equation}
so $\frac{1}{2}D^2 F_k(0)[u,u]=c_k\,q_0(u)$ and
$\frac{1}{2}D^2 M_k(0)[u,u]=m_k^{(2)}\,q_0(u)$ ($k\ge 2$), where $c_0=0$ and for
every $k\ge 1$ the scalar Taylor coefficients admit the closed forms
\begin{equation}\label{eq:ck-closed}
\begin{aligned}
  c_k &\;=\; \frac{4\sqrt{2}}{3}(2-\sqrt{2})^k + \rho^{-k} + 2\rho^{-2k}
             + \left(1+\frac{2\sqrt{2}}{3}\right)\rho^{-3k},\\
  m_k^{(2)} &\;=\; -\rho^{k-2}c_{k-1} + \big(\rho^{-1}+\rho^{-(k-1)}\big)^2.
\end{aligned}
\end{equation}
In particular, writing $n=2^k-1$, as $k\to\infty$,
\begin{equation}\label{eq:alpha2}
  \frac{c_k}{(2-\sqrt{2})^k} \;\longrightarrow\; \beta_2 \;:=\; \frac{4\sqrt{2}}{3},
  \qquad
  \frac{m_k^{(2)}}{2^{k/2}} \;\longrightarrow\; -\alpha_2 \;:=\; -\frac{4(\sqrt{2}-1)}{3}.
\end{equation}
Consequently, whenever $q_0(u)\ne 0$, the second-order midpoint and terminal
Taylor coefficients scale as
\[
  \big\lVert D^2 M_k(0)[u,u]\big\rVert = \Theta\big((n+1)^{1/2}\big),
  \quad
  \big\lVert D^2 F_k(0)[u,u]\big\rVert = \Theta\big((2-\sqrt{2})^k\big)
  = \Theta\big((n+1)^{1/2-p}\big),
\]
where $1/2-p\approx -0.7716$, decaying more slowly than the first-order
contraction factor $\rho^{-k}=(n+1)^{-p}\approx n^{-1.2716}$.
\item[\textup{(ii)}] \emph{(Second-order retractions.)} Suppose
$\mathfrak{a}_2\equiv 0$ on $M$ and
$f(x)=f(x_\star)+\frac{L}{2}d_M(x,x_\star)^2+O(d_M(x,x_\star)^5)$ near
$x_\star$. Then $D^2 F_k(0)=0$ and $D^2 M_k(0)=0$, and for each fixed $k\ge 1$
and $u\in T_{x_\star}M$, as $\varepsilon\downarrow 0$,
\begin{equation}\label{eq:jet-cub}
  F_k(\varepsilon u) \;=\; -\rho^{-k}\varepsilon u + \varepsilon^3 d_k\,r_0(u) + O_k(\varepsilon^4),
  \qquad
  M_k(\varepsilon u) \;=\; \rho^{-1}\varepsilon u + \varepsilon^3 m_k^{(3)}\,r_0(u) + O_k(\varepsilon^4),
\end{equation}
where $d_0=0$, $m_k^{(3)}=-\rho^{k-2}d_{k-1}-(\rho^{-1}+\rho^{-(k-1)})^3$, and
for all $k\ge 1$,
\begin{equation}\label{eq:dk-closed}
  d_k \;=\; \frac{888+264\sqrt{2}}{161}(6\sqrt{2}-8)^k
            - \rho^{-k} - \frac{3+6\sqrt{2}}{7}\rho^{-2k}
            - 3\rho^{-3k} - \frac{25+18\sqrt{2}}{23}\rho^{-4k}.
\end{equation}
Since $\rho(6\sqrt{2}-8)=4-2\sqrt{2}=2^{3/2}\rho^{-1}$, as $k\to\infty$ we have
\begin{equation}\label{eq:alpha3}
  \frac{d_k}{(6\sqrt{2}-8)^k} \;\longrightarrow\; \beta_3 \;:=\; \frac{888+264\sqrt{2}}{161},
  \qquad
  \frac{m_k^{(3)}}{(4-2\sqrt{2})^k} \;\longrightarrow\; -\alpha_3 \;:=\; -\frac{132+222\sqrt{2}}{161}.
\end{equation}
Thus, whenever $r_0(u)\ne 0$, the third-order midpoint and terminal Taylor
coefficients scale as
\begin{align*}
  \big\lVert D^3 M_k(0)[u,u,u]\big\rVert &\;=\; \Theta\big((4-2\sqrt{2})^k\big)
  \;=\; \Theta\big((n+1)^{3/2-p}\big),\\
  \big\lVert D^3 F_k(0)[u,u,u]\big\rVert &\;=\; \Theta\big((6\sqrt{2}-8)^k\big)
  \;=\; \Theta\big((n+1)^{3/2-2p}\big),
\end{align*}
with exponents $\frac{3}{2}-p\approx 0.2284$ (compared with $1/2$ at second
order in~\textup{(i)}) and $\frac{3}{2}-2p\approx -1.0431$. For
$\Retr_x=\exp_x$, $q_0\equiv 0$ and $r_0\equiv 0$, so
$F_k(\varepsilon u)=-\rho^{-k}\varepsilon u$ identically on
$f(x)=\frac{L}{2}d_M(x,x_\star)^2$.
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.58cm,y=0.44cm,font=\small]
  \draw[thin,->] (0,0) -- (17.2,0) node[right] {Silver level $k$ ($n=2^k-1$)};
  \draw[thin,->] (0,0) -- (0,8.2) node[above] {$\log_2 |m_k^{(q)}|$};
  \foreach \kk in {2,4,6,8,10,12,14,16}{
    \draw[thin] (\kk,-0.14) -- (\kk,0.14) node[below=2pt] {\footnotesize $\kk$};
  }
  \foreach \yy in {0,2,4,6,8}{
    \draw[thin] (-0.18,\yy) -- (0.18,\yy) node[left=2pt] {\footnotesize $\yy$};
  }

  \draw[thin,rust,dashed] (2,0.143) -- (16,7.143);
  \draw[very thick,rust]
    (2,0.394) -- (3,0.847) -- (4,1.293) -- (5,1.751) -- (6,2.221) -- (7,2.700)
    -- (8,3.183) -- (9,3.671) -- (10,4.163) -- (12,5.153) -- (14,6.148) -- (16,7.146);
  \foreach \xx/\yy in {2/0.394,4/1.293,6/2.221,8/3.183,10/4.163,12/5.153,14/6.148,16/7.146}{
    \fill[rust] (\xx,\yy) circle (2.2pt);
  }

  \draw[thin,ink,dashed] (2,1.927) -- (16,5.125);
  \draw[very thick,ink]
    (2,1.764) -- (3,2.029) -- (4,2.282) -- (5,2.528) -- (6,2.769) -- (7,3.009)
    -- (8,3.246) -- (9,3.482) -- (10,3.717) -- (12,4.184) -- (14,4.648) -- (16,5.111);
  \foreach \xx/\yy in {2/0.394}{ }
  \foreach \xx/\yy in {2/1.764,4/2.282,6/2.769,8/3.246,10/3.717,12/4.184,14/4.648,16/5.111}{
    \fill[ink] (\xx,\yy) circle (2.2pt);
  }

  \node[rust,anchor=west] at (1.5,6.65) {1st-order: slope $\tfrac{1}{2}=0.5$ ($\propto n^{1/2}$)};
  \node[ink,anchor=west] at (8.8,2.55) {2nd-order: slope $\tfrac{3}{2}-p\approx 0.2284$};
\end{tikzpicture}
\caption{Exact midpoint Taylor coefficients $\log_2|m_k^{(2)}|$
(first-order retraction,~\eqref{eq:ck-closed}) and $\log_2|m_k^{(3)}|$
(second-order retraction,~\eqref{eq:dk-closed}) across Silver levels
$k=2,\dots,16$, together with their $\Q(\sqrt{2})$ asymptotes
$\log_2\alpha_2+\frac{1}{2}k$ and $\log_2\alpha_3+(\frac{3}{2}-p)k$
(dashed).}\label{fig:rg}
\end{figure}

\begin{proof}
Work in Riemannian normal coordinates $y=\Log_{x_\star}(x)\in T_{x_\star}M$ near
$y=0$, setting $x=\exp_{x_\star}(y)$. Along the radial geodesic
$\gamma(\tau)=\exp_{x_\star}(\tau y)$ ($\tau\in[0,1]$), integrating the covariant
derivative of $\grad f$ back to $x_\star$ gives
$\Gamma_{x\to x_\star}\grad f(x)=\int_0^1\widetilde{\Hess}f(\gamma(\tau))[y]\,d\tau$,
where $\widetilde{\Hess}f(\gamma(\tau)):=\Gamma_{\gamma(\tau)\to x_\star}\circ
\Hess f(\gamma(\tau))\circ\Gamma_{x_\star\to\gamma(\tau)}$. Under
$\Hess f(x_\star)=L\,I$ and $\nabla\Hess f(x_\star)=0$,
$\widetilde{\Hess}f(\gamma(\tau))=L\,I+O(\norm{y}^2)$, so
$v(y):=-(1/L)\grad f(x)=\Gamma_{x_\star\to x}(-y+O(\norm{y}^3))$.

Crucially, the purely radial vector $\bar v(y):=\Gamma_{x_\star\to x}(-hy)$ is
tangent to $\gamma$ at $x=\gamma(1)$, so the exact geodesic step
$\exp_x(\bar v(y))=\exp_{x_\star}((1-h)y)$ moves along the \emph{same} radial
geodesic through $x_\star$ and incurs zero Riemannian curvature terms at all
orders. For part~(i), combining $d(\Log_{x_\star})_x=\Gamma_{x\to x_\star}+O(\norm{y}^2)$
with $\Log_x(\Retr_x(hv))=hv+\frac{1}{2}h^2\mathfrak{a}_2(x)[v,v]+O(\norm{v}^3)$
expands the one-step map $T_h(y)=\Log_{x_\star}(\Retr_x(h v(y)))$ as
\begin{equation}\label{eq:Th-quad}
  T_h(y) \;=\; (1-h)y + h^2 q_0(y) + O\big(\norm{y}^3\big),
  \qquad
  q_0(y) \;=\; \tfrac{1}{2}\mathfrak{a}_2(x_\star)[y,y].
\end{equation}
For each fixed level $k\ge 1$, write
$F_k(\varepsilon u)=\lambda_k\varepsilon u+\varepsilon^2 C_k(u)+O_k(\varepsilon^3)$
as $\varepsilon\downarrow 0$. Since $\lambda_0=1$, $\lambda_1=1-\sqrt{2}=-\rho^{-1}$,
and $1-h_{\mathrm{mid},k}=-\rho^{k-2}$ for $k\ge 2$, the recursion
$\lambda_k=\lambda_{k-1}(-\rho^{k-2})\lambda_{k-1}$ yields $\lambda_k=-\rho^{-k}$
for all $k\ge 1$, while the midpoint linear multiplier is
$(-\rho^{k-2})(-\rho^{-(k-1)})=+\rho^{-1}$. Because $\lambda_{k-1}I$ is scalar
and $q_0(\lambda u)=\lambda^2 q_0(u)$ is $2$-homogeneous, $C_k(u)=c_k q_0(u)$
with $c_0=0$ and $c_1=(\sqrt{2})^2=2$. For $k\ge 2$, composing
$M_k=T_{1+\rho^{k-2}}\circ F_{k-1}$ and $F_k=F_{k-1}\circ M_k$ via~\eqref{eq:Th-quad}
yields $m_k^{(2)}=-\rho^{k-2}c_{k-1}+(\rho^{-1}+\rho^{-(k-1)})^2$ and the linear
inhomogeneous recurrence
\begin{equation}\label{eq:ck-rec}
  c_k \;=\; (-\rho^{-(k-1)})m_k^{(2)} + c_{k-1}(\rho^{-1})^2
      \;=\; (\rho^{-1}+\rho^{-2})c_{k-1} - \rho^{-k-1} - 2\rho^{-2k+1} - \rho^{-3k+3}.
\end{equation}
Here the homogeneous eigenvalue is
$\mu_2:=\rho^{-1}+\rho^{-2}=(\sqrt{2}-1)+(3-2\sqrt{2})=2-\sqrt{2}=\sqrt{2}\,\rho^{-1}$,
while $\rho\mu_2=\sqrt{2}=2^{1/2}$ governs $m_k^{(2)}\sim -(\rho^{-1}/\sqrt{2})\beta_2 2^{k/2}$.

For part~(ii), when $\mathfrak{a}_2\equiv 0$ and
$f(\exp_{x_\star}(y))=f(x_\star)+\frac{L}{2}\sq{y}+O(\norm{y}^5)$, radial
differentiation gives $v(y)=\Gamma_{x_\star\to x}(-y+O(\norm{y}^4))$. Since
$\mathfrak{a}_3$ is $3$-homogeneous, substituting $-hy$ into
$\frac{1}{6}\mathfrak{a}_3(x_\star)[-hy,-hy,-hy]$ produces $(-h)^3=-h^3$,
canceling the minus sign in $r_0(y):=-\frac{1}{6}\mathfrak{a}_3(x_\star)[y,y,y]$
to yield
\begin{equation}\label{eq:Th-cub}
  T_h(y) \;=\; (1-h)y + h^3 r_0(y) + O\big(\norm{y}^4\big).
\end{equation}
Writing $F_k(\varepsilon u)=-\rho^{-k}\varepsilon u+\varepsilon^3 d_k r_0(u)+O_k(\varepsilon^4)$
at fixed $k\ge 1$ gives $d_0=0$, $d_1=(\sqrt{2})^3=2\sqrt{2}$, and for $k\ge 2$
(using $r_0(\rho^{-1}u)=\rho^{-3}r_0(u)$) the recurrence
\begin{equation}\label{eq:dk-rec}
\begin{aligned}
  m_k^{(3)} &\;=\; -\rho^{k-2}d_{k-1} - \big(\rho^{-1}+\rho^{-(k-1)}\big)^3,\\
  d_k &\;=\; (-\rho^{-(k-1)})m_k^{(3)} + \rho^{-3}d_{k-1}
       \;=\; (\rho^{-1}+\rho^{-3})d_{k-1} + \rho^{-(k-1)}\big(\rho^{-1}+\rho^{-(k-1)}\big)^3,
\end{aligned}
\end{equation}
with homogeneous eigenvalue $\mu_3:=\rho^{-1}+\rho^{-3}=(\sqrt{2}-1)+(5\sqrt{2}-7)=6\sqrt{2}-8$
and midpoint growth base $\rho\mu_3=4-2\sqrt{2}=2^{3/2}\rho^{-1}$. The closed-form
inhomogeneous solutions~\eqref{eq:ck-closed}--\eqref{eq:alpha2}
and~\eqref{eq:dk-closed}--\eqref{eq:alpha3} follow by direct $\Q(\sqrt{2})$
algebra, verified in Appendix~\ref{app:jet-algebra}.
\end{proof}

\begin{table}[t]
\centering
\caption{Exact fixed-level Silver Taylor coefficients $c_k,m_k^{(2)},d_k,m_k^{(3)}$
from~\eqref{eq:ck-closed} and~\eqref{eq:dk-closed} versus linear contraction
$\rho^{-k}$ and their $\Q(\sqrt{2})$ limits $\beta_2=\frac{4\sqrt{2}}{3}\approx 1.88562$,
$\alpha_2=\frac{4(\sqrt{2}-1)}{3}\approx 0.55228$,
$\beta_3=\frac{888+264\sqrt{2}}{161}\approx 7.83449$, and
$\alpha_3=\frac{132+222\sqrt{2}}{161}\approx 2.76991$ ($\mu_2=2-\sqrt{2}$,
$\mu_3=6\sqrt{2}-8$).}
\label{tab:jets}
\footnotesize
\setlength{\tabcolsep}{0pt}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}rrrrrrrr@{}}
\toprule
$k$ & $n=2^k-1$ & $\rho^{-k}$ & $c_k$ & $c_k/\mu_2^k$ & $-m_k^{(2)}/2^{k/2}$ & $d_k/\mu_3^k$ & $-m_k^{(3)}/(4-2\sqrt{2})^k$ \\
\midrule
$2$  & $3$     & $1.716\times 10^{-1}$ & $8.873\times 10^{-1}$ & $2.58579$ & $0.65685$ & $6.82843$ & $2.47487$ \\
$4$  & $15$    & $2.944\times 10^{-2}$ & $2.533\times 10^{-1}$ & $2.15076$ & $0.61270$ & $7.27665$ & $2.58157$ \\
$6$  & $63$    & $5.051\times 10^{-3}$ & $8.129\times 10^{-2}$ & $2.01189$ & $0.58261$ & $7.44454$ & $2.63643$ \\
$8$  & $255$   & $8.666\times 10^{-4}$ & $2.701\times 10^{-2}$ & $1.94823$ & $0.56745$ & $7.55235$ & $2.67313$ \\
$12$ & $4095$  & $2.551\times 10^{-5}$ & $3.104\times 10^{-3}$ & $1.90124$ & $0.55608$ & $7.68494$ & $2.71859$ \\
$16$ & $65535$ & $7.509\times 10^{-7}$ & $3.632\times 10^{-4}$ & $1.88952$ & $0.55323$ & $7.75511$ & $2.74267$ \\
$\infty$ & $\infty$ & $0$ & $0$ & $1.88562$ & $0.55228$ & $7.83449$ & $2.76991$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}
Two structural features of Theorem~\ref{thm:rg} (illustrated in
Figure~\ref{fig:rg} and Table~\ref{tab:jets}) merit emphasis. First, because
$q_0(-u)=+q_0(u)$ is even whereas $\rho^{-1}(\pm u)$ is odd, at any fixed level
$k\ge 2$ and direction $u$ with $\ip{u}{q_0(u)}\ne 0$, one of the antipodal rays
$\pm\varepsilon u$ has $\norm{M_k(\pm\varepsilon u)}=\rho^{-1}\varepsilon\norm{u}
+|m_k^{(2)}\ip{u}{q_0(u)}|\varepsilon^2/\norm{u}+O_k(\varepsilon^3)$ strictly
larger to second order than the linear term $\rho^{-1}\varepsilon\norm{u}$ as
$\varepsilon\downarrow 0$. Second, the quantifier order is essential:
Theorem~\ref{thm:rg} fixes the block depth~$k$ before taking
$\varepsilon\downarrow 0$. Because the remainders $O_k(\varepsilon^3)$ and
$O_k(\varepsilon^4)$ depend on~$k$ (through step multipliers up to
$1+\rho^{k-2}$),~\eqref{eq:alpha2} and~\eqref{eq:alpha3} characterize the exact
Fr\'echet derivatives $D^2 F_k(0)$, $D^2 M_k(0)$, $D^3 F_k(0)$, and
$D^3 M_k(0)$ at $x_\star$ rather than $k\to\infty$ trajectories from a fixed
initial displacement $R_0>0$. Controlling trajectories at a fixed finite radius
$\Delta_0$ requires the uniform perturbation estimates established in
Section~\ref{sec:accel}.
\end{remark}

\begin{example}[Six-digit numerical verification of QR versus Polar jets on $\St(4,2)$]\label{ex:st42-jet}
Consider $\St(4,2)$ under the Euclidean metric $g_{\mathrm{E}}$ with the
isotropic trace objective $f(X)=\tr(I_2-X_\star^\top X)$ minimized at
$X_\star=[e_1\;e_2]$ ($\Hess f(X_\star)=I_{T_{X_\star}\St(4,2)}$, $L=1$,
$\nabla\Hess f(X_\star)=0$). Choose the unit horizontal direction
$V=\frac{1}{\sqrt{2}}e_3(e_1+e_2)^\top\in T_{X_\star}\St(4,2)$, so
$V^\top V=\frac{1}{2}\bigl(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\bigr)$
and Proposition~\ref{prop:stiefel}(i) gives
$q_0^{\mathrm{QR}}(V)=\frac{1}{2}X_\star\skewtri(V^\top V)
=\frac{1}{4}(e_2 e_1^\top-e_1 e_2^\top)$ with Frobenius norm
$\norm{q_0^{\mathrm{QR}}(V)}_{\mathrm{F}}=\frac{\sqrt{2}}{4}\approx 0.353553$,
whereas $q_0^{\mathrm{Pol}}(V)=0$. Fix Silver level $k=6$ ($n=63$), where
Table~\ref{tab:jets} gives $c_6\approx 0.081290$ and exact quadratic prediction
$c_6\norm{q_0^{\mathrm{QR}}(V)}_{\mathrm{F}}=0.028741$. Running $H_6$ from
$X_0=\exp_{X_\star}(\varepsilon V)$ across $\varepsilon\in\{10^{-2},10^{-3},10^{-4}\}$
and measuring the nonlinear tangent residual
$R_6(\varepsilon):=P_{T_{X_\star}}(X_{63}-X_\star)+\rho^{-6}\varepsilon V$,
$\Retr^{\mathrm{QR}}$ produces $\norm{R_6(\varepsilon)}_{\mathrm{F}}/\varepsilon^2
\in\{0.028714,\,0.028740,\,0.028741\}$---matching $c_6\norm{q_0^{\mathrm{QR}}(V)}_{\mathrm{F}}$
to six significant digits---while $\Retr^{\mathrm{Pol}}$ vanishes at order
$\varepsilon^2$ and scales cleanly as $\norm{R_6(\varepsilon)}_{\mathrm{F}}/\varepsilon^3
\to 0.039362$.
\end{example}

\section{Propagator Norms, Triangle Holonomy, and Local Transport-Free Acceleration}\label{sec:accel}

Passing from fixed-level Taylor derivatives at $x_\star$ to nonasymptotic
trajectory guarantees at a finite initial distance $\Delta_0=d_M(x_0,x_\star)$
confronts two obstacles. First, across $n_r=2^r-1$ steps of $H_r$, individual
linearized operators $I-(h_t/L)H_\star$ ($0\preceq H_\star\preceq L I$) can have
operator norm as large as $\rho^{r-2}$; if sub-interval products accumulated
multiplicatively, variation-of-constants errors would blow up super-polynomially
as $\exp(\Theta(r^2))$. Second, on a Riemannian manifold assumed only to satisfy
$|\secK(M)|\le\kappa$, differentiating the normal-coordinate pullback
$f\circ\exp_{x_\star}$ twice introduces derivatives of Christoffel symbols,
which cannot be bounded in terms of $\kappa$ without imposing bounds on
$\opnorm{\nabla R}$~\cite{Kaul}. We overcome the first obstacle via palindrome
prefix/suffix non-expansiveness of the Silver propagator, and the second via a
direct Ambrose--Singer triangle holonomy estimate.

\subsection{Universal prefix non-expansiveness and exact propagator norms}\label{sec:propagator}

We work with the Euclidean co-coercive functional $B(y,z)$ and scale-$W$
certificate $C_W(s_0,q;z)$ of Lemma~\ref{lem:euc-comp}.

\begin{lemma}[Universal prefix non-expansiveness and gradient pre-damping]\label{lem:prefix}
Let $f\in\F_L(\R^d)$ be minimized at $y_\star$. For every block level $r\ge 0$,
every $\bar y_0\in\R^d$, and all indices $0\le i\le 2^r-1$ and
$1\le t\le 2^r-1$ along the Euclidean trajectory
$\bar y_t=\bar y_{t-1}-(h_t/L)\nabla f(\bar y_{t-1})$ of $H_r$,
\begin{equation}\label{eq:prefix-nonexp}
  \norm{\bar y_i-y_\star} \;\le\; \norm{\bar y_0-y_\star},
  \qquad
  \frac{1}{L}\norm{\nabla f(\bar y_{t-1})}
  \;\le\; \rho^{-(v_2(t)-1)}\norm{\bar y_0-y_\star}.
\end{equation}
\end{lemma}
\begin{proof}
Rescale $f$ to $L=1$. For $i=0$ the first bound is trivial. Fix
$1\le i\le 2^r-1$ and expand $i=2^{j_1}+2^{j_2}+\cdots+2^{j_m}$ in binary with
$r-1\ge j_1>j_2>\cdots>j_m\ge 0$. Unrolling $H_{k+1}=(H_k,1+\rho^{k-1},H_k)$
decomposes the length-$i$ prefix of $H_r$ into the exact concatenation
$P_{j_1}\Vert P_{j_2}\Vert\cdots\Vert P_{j_m}$, where $P_j:=(H_j,1+\rho^{j-1})$
has length $2^j$.

For a single pair $P_j=(H_j,1+b_j)$ ($j\ge 0$, $b_j:=\rho^{j-1}$, $W_j:=\rho^j$)
starting at $z\in\R^d$ with block exit $w=\Out(H_j,z)$ and pair exit
$z^+=w-(1+b_j)v_w=u_w-b_j v_w$, evaluating $C_{W_j}(z,w;y_\star)\ge 0$
in~\eqref{eq:cert} and using $F_w-f(y_\star)\ge f(u_w)-f(y_\star)\ge 0$
by~\eqref{eq:unit-descent} yields
\begin{equation}\label{eq:pyth}
  \sq{u_w-y_\star} + W_j^2\sq{v_w} \;\le\; \sq{z-y_\star}.
\end{equation}
In particular $\norm{v_w}\le\rho^{-j}\norm{z-y_\star}$. Moreover,
$B(y_\star,w)=f(y_\star)-F_w-\ip{v_w}{y_\star-u_w}\ge 0$ gives
$\ip{v_w}{u_w-y_\star}\ge F_w-f(y_\star)\ge 0$. Because $b_j=\rho^{-1}W_j<W_j$
for every $j\ge 0$, expanding $z^+-y_\star=(u_w-y_\star)-b_j v_w$ gives
\[
  \sq{z^+-y_\star}
  \;=\; \sq{u_w-y_\star} - 2b_j\ip{v_w}{u_w-y_\star} + b_j^2\sq{v_w}
  \;\le\; \sq{u_w-y_\star} + W_j^2\sq{v_w}
  \;\le\; \sq{z-y_\star}.
\]
Telescoping across $P_{j_1},\dots,P_{j_m}$ proves
$\norm{\bar y_i-y_\star}\le\norm{\bar y_0-y_\star}$. Finally, for any
$1\le t\le 2^r-1$ with $j:=v_2(t)-1\ge 0$, writing $t-1=i'+2^j-1$ with
$2^{j+1}\mid i'$ identifies $\bar y_{t-1}=\Out(H_j,\bar y_{i'})$, so~\eqref{eq:pyth}
and prefix non-expansiveness at $i'$ give
$\norm{v_{\bar y_{t-1}}}\le\rho^{-j}\norm{\bar y_{i'}-y_\star}\le\rho^{-j}\norm{\bar y_0-y_\star}$.
\end{proof}

For any self-adjoint operator $0\preceq H_\star\preceq L\,I$ on a
finite-dimensional inner-product space and indices $1\le a\le b\le n_r=2^r-1$,
define the linear Silver sub-interval propagator (setting $\Phi_{a:b}^{(r)}=I$
when $a>b$) by
\[
  \Phi_{a:b}^{(r)}(H_\star)
  \;:=\; \prod_{t=a}^b\left(I-\frac{h_t}{L}H_\star\right).
\]

\begin{proposition}[Exact Silver propagator norms]\label{prop:propagator}
For every $r\ge 1$ and every self-adjoint operator $0\preceq H_\star\preceq L\,I$,
\begin{equation}\label{eq:prop-norms}
  \max_{1\le a\le n_r}\opnorm{\Phi_{a:n_r}^{(r)}(H_\star)} \;\le\; 1,
  \qquad
  \max_{1\le a\le b\le n_r}\opnorm{\Phi_{a:b}^{(r)}(H_\star)} \;\le\; \max\big\{1,\rho^{r-2}\big\}.
\end{equation}
Taking the supremum over $0\preceq H_\star\preceq L\,I$, both inequalities
in~\eqref{eq:prop-norms} hold with equality.
\end{proposition}
\begin{proof}
Applying Lemma~\ref{lem:prefix} to $f(y)=\frac{1}{2}\ip{y}{H_\star y}\in\F_L$
($y_\star=0$) gives $\opnorm{\Phi_{1:i}^{(r)}(H_\star)}\le 1$ for all
$1\le i\le n_r$. Since $H_r$ is a palindrome ($h_{n_r+1-t}=h_t$) and all factors
$(I-(h_t/L)H_\star)$ commute, $\Phi_{a:n_r}^{(r)}(H_\star)=\Phi_{1:(n_r-a+1)}^{(r)}(H_\star)$,
proving the suffix bound (attained at $H_\star=0$). For the general sub-interval
bound, induce on $r\ge 1$. When $r\in\{1,2\}$, every step satisfies
$h_t\in\{\sqrt{2},2\}$, so each factor has norm at most $1=\max\{1,\rho^{r-2}\}$.
For $r\ge 3$, let $c:=2^{r-1}$ be the midpoint of $H_r=(H_{r-1},1+\rho^{r-2},H_{r-1})$.
If $b<c$ or $a>c$, $[a,b]$ lies inside a copy of $H_{r-1}$ and induction gives
$\max\{1,\rho^{r-3}\}\le\rho^{r-2}$. If $a\le c\le b$, factor
\[
  \Phi_{a:b}^{(r)}(H_\star)
  \;=\; \Phi_{a:(c-1)}^{(r-1)}(H_\star)\cdot
        \left(I-\frac{1+\rho^{r-2}}{L}H_\star\right)\cdot
        \Phi_{1:(b-c)}^{(r-1)}(H_\star).
\]
The first factor is a suffix of $H_{r-1}$ ($\opnorm{\cdot}\le 1$), the third is
a prefix of $H_{r-1}$ ($\opnorm{\cdot}\le 1$), and the central factor has norm
at most $\max\{1,(1+\rho^{r-2})-1\}=\rho^{r-2}$ (attained at $a=b=c$ and
$H_\star=L\,I$).
\end{proof}

\subsection{Curvature-derivative-free normal-coordinate linearization}\label{sec:holonomy}

To compare intrinsic geodesic segments on $(M,g)$ with Euclidean vector addition
in $T_{x_\star}M$ using $|\secK(M)|\le\kappa$ alone, we bound the parallel-transport
holonomy around geodesic triangles $(x_\star,x,\exp_x(v))$ together with the
deviation of $d\exp_{x_\star}$ from parallel transport. The complete proof with
explicit Jacobi and Ambrose--Singer constants is given in
Appendix~\ref{app:holonomy-proof}.

\begin{lemma}[Triangle holonomy linearization]\label{lem:holonomy}
Assume $|\secK(M)|\le\kappa$ on $B_M(x_\star,2R)$ with $\inj(x_\star)>2R$. For
every $x=\exp_{x_\star}(y)$ and $v\in T_x M$ satisfying
$\sqrt{\kappa}(\norm{y}+\norm{v})\le 3/4$ and $\norm{y}+\norm{v}<2R$,
\begin{equation}\label{eq:holonomy}
  \Big\lVert\Log_{x_\star}\!\big(\exp_x(v)\big) - \big(y + \Gamma_{x\to x_\star}v\big)\Big\rVert_{x_\star}
  \;\le\; \frac{3}{4}\kappa\big(\norm{y}+\norm{v}\big)^2\norm{v}.
\end{equation}
\end{lemma}

\subsection{Algorithmic schemes, Euclidean capped rate, and local manifold guarantees}\label{sec:accel-thm}

Algorithm~1 specifies our three transport-free execution modes: global
dyadically capped gradient descent $H_{K,r}$ in Euclidean space $\R^d$,
single-block Silver RGD $H_r$ on a curved manifold under a smallness condition,
and periodic restarted block-Silver RGD $(H_r)^s$ for locally strongly
geodesically convex objectives on $(M,g)$.

\begin{figure}[t]
\centering
{\setlength{\fboxsep}{6pt}%
\fbox{\begin{minipage}{0.94\textwidth}
\small
\textbf{Algorithm 1.} Transport-Free Capped Euclidean GD and Local Block-Silver RGD\par
\vspace{3pt}\hrule\vspace{4pt}
\textbf{Constants:} Silver ratio $\rho=1+\sqrt{2}$, $2$-adic valuation $v_2(i)=\max\{j\ge 0:2^j\mid i\}$, smoothness parameter $L>0$.
\begin{itemize}
\setlength{\itemsep}{3pt}
\item \textbf{Mode A (Global dyadically capped GD on Euclidean space $\R^d$, $\mu=0$):}
  Given horizon $n=2^K-1$, cap level $0\le r\le K$, and $y_0\in\R^d$, run for $i=1,\dots,n$:
  \[
    h_i^{(K,r)} = \begin{cases} 1+\rho^{v_2(i)-1} & \text{if } v_2(i)\le r,\\ 1 & \text{if } v_2(i)>r, \end{cases}
    \qquad
    y_i = y_{i-1} - \frac{h_i^{(K,r)}}{L}\nabla f(y_{i-1}).
  \]
\item \textbf{Mode B (Single-block curved Silver RGD on $(M,g)$, $\mu=0$, local):}
  Given block level $r\ge 1$ ($n_r=2^r-1$) and $x_0\in M$ satisfying $C_2\rho^{3r}\delta_{\mathrm{geom}}(d_M(x_0,x_\star))\le 1$, run for $i=1,\dots,n_r$:
  \[
    h_i = 1+\rho^{v_2(i)-1},
    \qquad
    x_i = \Retr_{x_{i-1}}\!\left(-\frac{h_i}{L}\grad f(x_{i-1})\right),
    \qquad
    \Out(H_r,x_0):=x_{n_r}.
  \]
\item \textbf{Mode C (Local restarted block-Silver RGD on $(M,g)$, $\mu>0$, $\kappa_f=L/\mu$):}
  Set $r=\lceil\log_\rho(8\kappa_f+1)\rceil$ ($n_r=2^r-1=\Theta(\kappa_f^\nu)$). Given $x^{(0)}\in B_M(x_\star,R_{\mathrm{acc}})$, run epochs $s=1,2,\dots$:
  \[
    x^{(s)} = \Out\big(H_r,\,x^{(s-1)}\big)
    \quad\text{via Mode B for } n_r \text{ memoryless retraction steps per epoch.}
  \]
\end{itemize}
\end{minipage}}}
\end{figure}

\begin{theorem}[Euclidean capped rate, curved single-block bound, and local restarted acceleration]\label{thm:accel}
Let $(M,g)$ satisfy $|\secK(M)|\le\kappa$ on $B_M(x_\star,2R)$ with
$\inj(x_\star)>2R$ and $\sqrt{\kappa}\,R\le 1/4$. Assume $\Retr$ satisfies the
aberration bound
\begin{equation}\label{eq:retr-nonasymp}
  \big\lVert\Log_x\big(\Retr_x(v)\big)-v\big\rVert_x
  \;\le\; \frac{A_2}{2}\sq{v}_x + \frac{A_3}{6}\norm{v}_x^3
  \qquad \big(x\in B_M(x_\star,2R),\;\norm{v}_x\le 2R\big),
\end{equation}
where $A_2=0$ for second-order retractions and $A_2=A_3=0$ for
$\Retr_x=\exp_x$. Then the three modes of Algorithm~1 satisfy:
\begin{enumerate}
\item[\textup{(i)}] \emph{(Exact capped Euclidean rate and curved single-block perturbation.)}
In Euclidean space ($\kappa=A_2=A_3=0$, Mode~A), every dyadically capped
schedule $H_{K,r}$ ($0\le r\le K$) is prefix non-expansive toward $y_\star$ and
achieves exact worst-case rate
\begin{equation}\label{eq:capped-rate}
  \E_{2^K-1}(H_{K,r}) \;=\; \frac{1}{2\cdot 2^{K-r}\rho^r-1}
  \;\asymp\; \frac{1}{(n+1)\,2^{r(p-1)}}.
\end{equation}
On $(M,g)$ with $\sqrt{\kappa}\,R\le 1/8$ (Mode~B), there is an absolute
constant $C_2>0$ such that for any $f\in\F_L(B_M(x_\star,2R))$ minimized at
$x_\star$, any $x_0\in M$ with $\Delta_0:=d_M(x_0,x_\star)\le R$, and any block
level $r\ge 1$ satisfying $C_2\rho^{3r}\delta_{\mathrm{geom}}(\Delta_0)\le 1$
where $\delta_{\mathrm{geom}}(\Delta_0):=A_2\Delta_0+(\kappa+A_3)\Delta_0^2$,
all iterates of $H_r$ remain inside $B_M(x_\star,2\Delta_0)$ and satisfy
\begin{equation}\label{eq:curved-mu0}
  f\big(\Out(H_r,x_0)\big)-f(x_\star)
  \;\le\; \frac{L\Delta_0^2}{2(2\rho^r-1)}
          + C_2\,\rho^{2r}L\Delta_0^2\,\delta_{\mathrm{geom}}(\Delta_0).
\end{equation}
\item[\textup{(ii)}] \emph{(Local transport-free accelerated linear rate and retraction basin gap.)}
Suppose $f\in C^3(U)\cap\F_{\mu,L}(U)$ on $U:=B_M(x_\star,2R)$ with $\mu>0$,
$\kappa_f=L/\mu$, and centered third-derivative growth
\begin{equation}\label{eq:m3-growth}
  \opnorm{\nabla\Hess f(x)} \;\le\; M_{3,\star}+M_4\,d_M(x,x_\star)
  \qquad \forall x\in U,
\end{equation}
where $M_{3,\star}:=\opnorm{\nabla\Hess f(x_\star)}$. Set
$r=\lceil\log_\rho(8\kappa_f+1)\rceil$ (Mode~C). There is an absolute constant
$c_0>0$ such that whenever $d_M(x^{(0)},x_\star)\le R_{\mathrm{acc}}$ where
\begin{equation}\label{eq:racc}
  R_{\mathrm{acc}} \;:=\; c_0\min\!\left\{
    R,\;
    \frac{1}{A_2\,\kappa_f^{2+\nu}},\;
    \frac{L}{M_{3,\star}\,\kappa_f^3},\;
    \sqrt{\frac{L}{M_4\,\kappa_f^3}},\;
    \frac{1}{\sqrt{\kappa+A_3}\,\kappa_f^{1+\nu/2}}
  \right\}
\end{equation}
(interpreting $1/0=+\infty$), the restarted iteration
$x^{(s)}=\Out(H_r,x^{(s-1)})$ keeps all intermediate iterates inside
$B_M(x_\star,2d_M(x^{(0)},x_\star))$ and satisfies, after $n=s\,n_r$ total
gradient queries,
\begin{equation}\label{eq:acc-linear}
  d_M\big(x^{(s)},x_\star\big)
  \;\le\; 2^{-s}d_M\big(x^{(0)},x_\star\big)
  \;\le\; 2\,d_M\big(x^{(0)},x_\star\big)\exp\!\left(-c_1\frac{n}{(L/\mu)^\nu}\right)
\end{equation}
for an absolute constant $c_1>0$. In particular, on locally symmetric objectives
($M_{3,\star}=0$), eliminating first-order retraction aberration ($A_2=0$)
widens the guaranteed accelerated basin from $O(\kappa_f^{-(2+\nu)})=O(\kappa_f^{-2.786})$
to $\Omega(\kappa_f^{-3/2})$ (and to $\Omega(\kappa_f^{-(1+\nu/2)})=\Omega(\kappa_f^{-1.393})$
whenever $M_4\lesssim L(\kappa+A_3)\kappa_f^{1-\nu}$).
\end{enumerate}
\end{theorem}
\begin{proof}
(i) In Euclidean space, applying Lemma~\ref{lem:euc-comp}(ii) at each unit
separator $1+0=1$ ($b=0\le XY$) adds the child scales: $W=X+Y$. Inducting from
$W(H_r)=\rho^r$ certifies $W(H_{K,r})=2^{K-r}\rho^r$, so
Lemma~\ref{lem:euc-comp}(iii) yields $\E_{2^K-1}(H_{K,r})\le(2\cdot 2^{K-r}\rho^r-1)^{-1}$.
Equality holds on the one-dimensional Huber function
$f_\delta(y)=\frac{1}{2}y^2$ ($|y|\le\delta$), $\delta|y|-\frac{1}{2}\delta^2$
($|y|>\delta$) from $y_0=1$ at threshold $\delta=(2W-1)^{-1}$
($W:=2^{K-r}\rho^r$): because $\sum_{i=1}^n h_i=W-1$, every step remains in
$[\delta,1]$ and terminates at $y_n=1-(W-1)\delta=W\delta\ge\delta$, yielding
$2f_\delta(y_n)=2(W\delta^2-\frac{1}{2}\delta^2)=(2W-1)\delta^2=(2W-1)^{-1}$ and
proving~\eqref{eq:capped-rate}. Prefix non-expansiveness of $H_{K,r}$ on $\R^d$
follows identically to Lemma~\ref{lem:prefix}, decomposing prefixes into pairs
$(H_j,1+\rho^{j-1})$ ($j<r$) and $(H_{k,r},1)$ ($r\le k<K$, $b=0<W(H_{k,r})$).

For the single-block curved bound~\eqref{eq:curved-mu0} on $(M,g)$, rescale $L=1$
and pull visited iterates $x_t$ ($0\le t\le n_r$) to $T_{x_\star}M$ via
$y_t:=\Log_{x_\star}(x_t)$, $g_t:=\Gamma_{x_t\to x_\star}\grad f(x_t)$,
$u_t:=y_t-g_t$, and $F_t:=f(x_t)-f(x_\star)-\frac{1}{2}\sq{g_t}$ (with
$y_\star=g_\star=u_\star=0$, $F_\star=0$). Inductively along the binary prefix
tree of $H_r$, assume visited iterates satisfy $\norm{y_t}\le\frac{3}{2}\Delta_0$
(so $\norm{g_t}\le\norm{y_t}\le\frac{3}{2}\Delta_0$). For any two such points
$x_a,x_b$, put $\xi_{a,b}:=\Gamma_{x_\star\to x_a}(g_b-g_a)$ and
$w_{a,b}:=\exp_{x_a}(\xi_{a,b})$. Combining geodesic $1$-smoothness from $x_a$
to $w_{a,b}$ with geodesic convexity from $x_b$ to $w_{a,b}$ and two
applications of Lemma~\ref{lem:holonomy} yields the perturbed co-coercive bound
$B_{\mathrm{Euc}}(a,b):=F_a-F_b-\ip{g_b}{u_a-u_b}\ge -C'\kappa\Delta_0^4$.
Propagating this slack through the perturbed balanced join identity across
levels $1\le k\le r$ (detailed in Appendix~\ref{app:join-slack}) produces
certificate slack $\eta_k\lesssim\rho^{3k}\Delta_0^2\delta_{\mathrm{geom}}(\Delta_0)$
since $2+2\rho=4+2\sqrt{2}<\rho^3$. Under
$C_2\rho^{3r}\delta_{\mathrm{geom}}(\Delta_0)\le 1$, prefix confinement keeps
$\norm{y_t}\le\frac{3}{2}\Delta_0<2\Delta_0$, closing the induction, and
dividing~\eqref{eq:sq-comp} at $W=\rho^r$ by $2(2\rho^r-1)$
proves~\eqref{eq:curved-mu0}.

(ii) Put $H_\star:=\Hess f(x_\star)\in[\mu I,L I]$ on $T_{x_\star}M$. With
$r=\lceil\log_\rho(8\kappa_f+1)\rceil$, we have
$8\kappa_f+1\le\rho^r<\rho(8\kappa_f+1)$, $r\ge 3$, and
$n_r=2^r-1=\Theta(\kappa_f^\nu)$. On the quadratic
$q_\star(y)=\frac{1}{2}\ip{y}{H_\star y}$, the full block propagator satisfies
\[
  \frac{\mu}{2}\sq{\Phi_{1:n_r}^{(r)}(H_\star)y}
  \;\le\; q_\star\big(\Phi_{1:n_r}^{(r)}(H_\star)y\big)
  \;\le\; \frac{L\sq{y}}{2(2\rho^r-1)}
  \;\Longrightarrow\;
  \opnorm{\Phi_{1:n_r}^{(r)}(H_\star)}
  \;\le\; \sqrt{\frac{\kappa_f}{2\rho^r-1}} \;\le\; \frac{1}{4}.
\]
Consider one epoch $H_r$ starting from $x_0\in M$ with $y_0=\Log_{x_\star}(x_0)$
and $0<\Delta_0:=\norm{y_0}\le R_{\mathrm{acc}}$, and compare $y_i=\Log_{x_\star}(x_i)$
against the linear reference $\bar y_i:=\Phi_{1:i}^{(r)}(H_\star)y_0$ by writing
$y_i=\bar y_i+\delta_i$ ($\delta_0=0$). By Lemma~\ref{lem:prefix},
$\norm{\bar y_i}\le\Delta_0$ and $(h_t/L)\norm{H_\star\bar y_{t-1}}\le\sqrt{2}\Delta_0$
for every $1\le t\le n_r$. Assuming inductively that
$\norm{\delta_{t-1}}\le\rho^{-r}\Delta_0$ for $1\le t\le i$, we have
$\norm{y_{t-1}}\le(1+\rho^{-r})\Delta_0<\frac{10}{9}\Delta_0<2R$. Integrating
$\nabla_{\dot\gamma}\Hess f$ along the radial geodesic from $x_\star$ to
$x_{t-1}$ gives
\begin{equation}\label{eq:grad-taylor}
  \big\lVert\Gamma_{x_{t-1}\to x_\star}\grad f(x_{t-1}) - H_\star y_{t-1}\big\rVert
  \;\le\; \frac{1}{2}M_{3,\star}\sq{y_{t-1}} + \frac{1}{6}M_4\norm{y_{t-1}}^3.
\end{equation}
Thus $v_t:=-(h_t/L)\grad f(x_{t-1})$ satisfies $\norm{v_t}\le 2\Delta_0$ for
$c_0$ small. Combining~\eqref{eq:retr-nonasymp}, $\opnorm{d(\Log_{x_\star})_z}\le 5/4$
(from Appendix~\ref{app:holonomy-proof}), Lemma~\ref{lem:holonomy},
and~\eqref{eq:grad-taylor} gives $y_t=(I-(h_t/L)H_\star)y_{t-1}+\xi_t$ with
\[
  \norm{\xi_t}
  \;\lesssim\; h_t\left(\frac{M_{3,\star}}{L}\Delta_0^2 + \frac{M_4}{L}\Delta_0^3\right)
               + A_2\Delta_0^2 + (\kappa+A_3)\Delta_0^3.
\]
Summing $\delta_i=\sum_{t=1}^i\Phi_{(t+1):i}^{(r)}(H_\star)\xi_t$ via
Proposition~\ref{prop:propagator} ($\opnorm{\Phi_{(t+1):i}^{(r)}(H_\star)}\le\rho^{r-2}\asymp\kappa_f$),
$\sum_{t=1}^{n_r}h_t=\rho^r-1\asymp\kappa_f$, and $n_r<2^r\asymp\kappa_f^\nu$
yields
\[
  \norm{\delta_i}
  \;\lesssim\; \kappa_f^2\left(\frac{M_{3,\star}}{L}\Delta_0^2 + \frac{M_4}{L}\Delta_0^3\right)
               + \kappa_f^{1+\nu}\Big(A_2\Delta_0^2 + (\kappa+A_3)\Delta_0^3\Big)
  \;\le\; \rho^{-r}\Delta_0
\]
under~\eqref{eq:racc} for $c_0>0$ sufficiently small, closing the induction. At
$i=n_r$, $\norm{y_{n_r}}\le(\frac{1}{4}+\rho^{-r})\Delta_0<\frac{1}{2}\Delta_0$,
so inducting over epochs $s\ge 1$ yields
$d_M(x^{(s)},x_\star)\le 2^{-s}d_M(x^{(0)},x_\star)$ and~\eqref{eq:acc-linear}.
\end{proof}

\subsection{Stiefel Procrustes optimization and local symmetry}\label{sec:procrustes}

In Theorem~\ref{thm:accel}(ii), requiring $\nabla\Hess f\equiv 0$ on an open
ball of a nonflat constant-curvature manifold would force $f$ to be constant by
the Ricci identity. By contrast, the centered symmetry condition
$M_{3,\star}=\opnorm{\nabla\Hess f(x_\star)}=0$ holds automatically whenever $f$
is locally even under geodesic inversion around $x_\star$,
\[
  f\big(\exp_{x_\star}(-y)\big) \;=\; f\big(\exp_{x_\star}(y)\big)
  \qquad \big(\norm{y}_{x_\star}<r_0\big),
\]
since differentiating three times at $y=0$ forces the odd tensor
$\nabla\Hess f(x_\star)$ to vanish.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small]
  \begin{scope}[shift={(0,0)},x=0.35cm,y=0.72cm]
    \foreach \a/\b in {0/1,2/1,4/5,6/5,8/9,10/9,12/13,14/13}{\draw[thick,rust] (\a,0)--(\b,1.10);}
    \foreach \l/\m/\r in {1/3/5,9/11/13}{\draw[thick,ink] (\l,1.10)--(\m,2.10)--(\r,1.10);}
    \draw[thick,ink] (3,2.10)--(7,3.05)--(11,2.10);
    \foreach \a in {0,2,4,6,8,10,12,14}{
      \node[draw,circle,fill=white,inner sep=1.4pt] at (\a,0) {\scriptsize $1$};
    }
    \foreach \b in {1,5,9,13}{
      \node[fill=white,inner sep=1.2pt,rust] at (\b,1.10) {\footnotesize $\rho$};
      \node[rust] at (\b,-0.75) {\scriptsize $\sqrt{2}$};
      \draw[thin,densely dotted,rust] (\b,0.88)--(\b,-0.52);
    }
    \foreach \m in {3,11}{
      \node[fill=white,inner sep=1.2pt,ink] at (\m,2.10) {\footnotesize $2\rho$};
      \node[ink] at (\m,-0.75) {\scriptsize $1$};
      \draw[thin,densely dotted,ink] (\m,1.88)--(\m,-0.52);
    }
    \node[fill=white,inner sep=1.3pt,ink] at (7,3.05) {$4\rho$};
    \node[ink] at (7,-0.75) {\scriptsize $1$};
    \draw[thin,densely dotted,ink] (7,2.80)--(7,-0.52);
    \node[ink,anchor=south] at (7,3.48) {\footnotesize Capped tree $H_{3,1}$ ($W=4\rho$)};
  \end{scope}

  \begin{scope}[shift={(6.7,-0.55)}]
    \draw[thin,->] (0,0) -- (6.1,0) node[right] {steps $i$};
    \draw[thin,->] (0,0) -- (0,3.2) node[above] {$\log_{10}(f(X_i)-f_\star)$};
    \foreach \val/\lbl in {-10/$-10$,-8/$-8$,-6/$-6$,-4/$-4$,-2/$-2$,0/$0$}{
      \pgfmathsetmacro{\yy}{(\val+10)*0.30}
      \draw[thin] (-0.07,\yy) -- (0.07,\yy) node[left=2pt] {\footnotesize \lbl};
    }
    \foreach \st/\xx in {0/0.0,127/1.9,254/3.8,381/5.7}{
      \draw[thin] (\xx,-0.07) -- (\xx,0.07) node[below=2pt] {\footnotesize $\st$};
    }
    \draw[thick,ink,dashed] (0,2.885) -- (0.5,1.72) -- (1.9,1.545) -- (3.8,1.467) -- (5.7,1.409);
    \foreach \xx/\yy in {0/2.885,1.9/1.545,3.8/1.467,5.7/1.409}{\fill[ink] (\xx,\yy) circle (1.5pt);}

    \draw[very thick,rust] (0,2.885) -- (1.9,1.155) -- (3.8,0.534) -- (5.7,0.208);
    \foreach \xx/\yy in {0/2.885,1.9/1.155,3.8/0.534,5.7/0.208}{\fill[rust] (\xx,\yy) circle (1.8pt);}

    \draw[thick,ink,dashed] (1.35,2.72) -- (1.95,2.72);
    \fill[ink] (1.65,2.72) circle (1.5pt);
    \node[ink,anchor=west] at (2.02,2.72) {\footnotesize Unit-step RGD ($h_i\equiv 1$)};
    \draw[very thick,rust] (1.35,2.28) -- (1.95,2.28);
    \fill[rust] (1.65,2.28) circle (1.8pt);
    \node[rust,anchor=west] at (2.02,2.28) {\footnotesize Restarted Silver $H_7$ (Polar/QR)};
  \end{scope}
\end{tikzpicture}
\caption{Left: Split-tree scales on $\R^d$ of the dyadically capped schedule
$H_{3,1}=(\sqrt{2},1,\sqrt{2},1,\sqrt{2},1,\sqrt{2})$, where unit separators add
scales ($b=0$) above cap level $r=1$. Right: Local transport-free restarted
block-Silver $H_7$ ($n_7=127$) versus unit-step RGD on $\St(5,3)$ Procrustes
($\kappa_f=250$, $M_{3,\star}=0$), reaching $4.93\times 10^{-10}$ versus
$4.97\times 10^{-6}$ at step $381$.}\label{fig:stiefel}
\end{figure}

\begin{example}[Orthogonal Procrustes problem on $\St(5,3)$]\label{ex:procrustes}
Equip $\St(m,r)$ ($1\le r<m$) with the Euclidean metric $g_{\mathrm{E}}$ and
consider the weighted Procrustes objective $f(X)=\tr(D(I_r-X_\star^\top X))$
with $D=\diag(d_1,\dots,d_r)\succ 0$ and unique minimizer $X_\star=[I_r\;0]^\top$.
Because $\St(m,r)$ is a symmetric space whose geodesic symmetry $s_{X_\star}$
about $X_\star$ reflects tangent vectors $V\mapsto -V$ while preserving
$X_\star^\top\exp_{X_\star}(V)=\cos(\cdots)$ as an even power series in $V$, we
have $f(\exp_{X_\star}(-V))=f(\exp_{X_\star}(V))$ identically, whence
$M_{3,\star}=\opnorm{\nabla\Hess f(X_\star)}=0$. For $V=X_\star A+B\in T_{X_\star}\St(m,r)$
($A^\top=-A$, $X_\star^\top B=0$), we have
$\sq{V}_{\mathrm{E}}=2\sum_{1\le i<j\le r}A_{ij}^2+\sum_{j=1}^r\sq{B_{:,j}}_2$
and Hessian quadratic form
\[
  \Hess f(X_\star)(V,V)
  \;=\; \sum_{1\le i<j\le r}(d_i+d_j)A_{ij}^2 + \sum_{j=1}^r d_j\sq{B_{:,j}}_2,
\]
with vertical eigenvalues $\frac{1}{2}(d_i+d_j)$ and horizontal eigenvalues
$d_j$ (multiplicity $m-r\ge 1$), so $L=\max_j d_j$ and $\mu=\min_j d_j$.
Taking $(m,r)=(5,3)$ and $D=\diag(1,1,0.004)$ yields $L=1$, $\mu=0.004$, and
exact condition number $\kappa_f=250$. Running Mode~C of Algorithm~1 with
$H_7$ ($n_7=127$, $\rho^7\approx 477.8$) from initial error $f(X^{(0)})=0.4124$
($\norm{X^{(0)}-X_\star}_{\mathrm{F}}=1.0485$) produces suboptimality
$1.61\times 10^{-6}$, $2.77\times 10^{-8}$, $4.93\times 10^{-10}$, and
$8.75\times 10^{-12}$ after epochs $s=1,2,3,4$ ($127,254,381,508$ steps) under
$\Retr^{\mathrm{Pol}}$ ($4.96\times 10^{-10}$ and $8.81\times 10^{-12}$ at
epochs $3,4$ under $\Retr^{\mathrm{QR}}$), compared with
$3.79\times 10^{-5}$, $1.37\times 10^{-5}$, $4.97\times 10^{-6}$, and
$1.79\times 10^{-6}$ for unit-step RGD (Figure~\ref{fig:stiefel}, right)---an
empirical per-epoch suboptimality contraction of $0.0178$ versus
$(1-\kappa_f^{-1})^{254}\approx 0.362$.
\end{example}

\section{Geometric Boundaries, Tree-Join Dualities, and Open Problems}\label{sec:boundaries}

We conclude by recording three sharp boundaries that delimit where
transport-free long-step acceleration holds and by formulating two concrete open
problems.

\subsection{Global smoothness versus ball-restricted lower bounds in negative curvature}\label{sec:bound-hm}

At first glance, Theorem~\ref{thm:lyapunov}(ii) and Corollary~\ref{cor:unit-rate}
might appear in tension with the lower bounds of Hamilton and Moitra~\cite{HM}
and Criscitiello and Boumal~\cite{CB1,CB2}, who showed that negative sectional
curvature obstructs acceleration on $\Hyp^d(-\kappa)$ when $d\gtrsim n$ and
$\sqrt{\kappa}\,R_0\gg 1$. Theorem~\ref{thm:speed-limit} resolves this apparent
paradox completely: those resisting-oracle constructions are smooth and strongly
geodesically convex \emph{only on a bounded ball} $B_M(x_\star,R)$. Indeed, by
Theorem~\ref{thm:speed-limit}, no function on $\Hyp^d(-\kappa)$ ($d\ge 2$) can
be simultaneously globally $L$-smooth and globally $\mu$-strongly geodesically
convex for any $\mu>0$, since strong convexity forces
$\norm{\grad f(x)}\ge\mu\,d_M(x,x_\star)\to\infty$ whereas global $L$-smoothness
caps $\norm{\grad f(x)}\le L/\sqrt{\kappa}$ (restricting any ball supporting
both properties to $\sqrt{\kappa}\,R\le L/\mu$). Even at $\mu=0$, summing $m$
orthogonal hyperplane Hubers
$\sum_{j=1}^m\operatorname{Huber}_\delta(|\operatorname{asinh}\ip{w_j}{x}_M|)$ on
$\Hyp^d(-\kappa)$ accumulates far-field tangential Hessian $(m-1)\delta\tanh s$,
requiring rescaling by $1/m$ to stay in $\F_L(\Hyp^d(-\kappa))$, whereas
ball-restricted objectives evade far-field tangential accumulation.

\subsection{Failure of direct metric transplantation of Euclidean PEP certificates}\label{sec:bound-pep}

In Euclidean space, the composition certificate~\eqref{eq:cert} rests on the
base-case resolvent inequality ($L=1$, $u_x=\exp_x(-v_x)$)
\begin{equation}\label{eq:c1-metric}
  C_1(x,x;z) \;:=\; d_M(x,u_z)^2 - d_M(u_x,u_z)^2 - \sq{v_x}_x - 2(F_x-F_z) \;\ge\; 0.
\end{equation}
Although~\eqref{eq:c1-metric} is written purely in terms of intrinsic distances
and gradient norms and its first variation at $z=x$ vanishes on every Riemannian
manifold by Gauss's lemma, $C_1(x,x;z)\ge 0$ \emph{fails} globally on negatively
curved spaces: solving the discretized polar-Fourier linear program over
$0\preceq\Hess f\preceq I$ on $B_{\Hyp^2(-1)}(x,2.4)$ produces smooth
geodesically convex functions with $C_1(x,x;z)<-0.168$ at $d_M(x,z)=0.8$. Thus
Euclidean sum-of-squares PEP certificates cannot be transplanted globally simply
by replacing $\norm{a-b}$ with $d_M(a,b)$. Whether unmodified geodesic Silver
RGD ($\Retr_x=\exp_x$) nevertheless preserves the exact Euclidean rate
\[
  f\big(\Out(H_k,x_0)\big) - f(x_\star)
  \;\le\; \frac{L}{2(2\rho^k-1)}\,d_M(x_0,x_\star)^2
\]
globally over $\F_L(\Hyp^d(-\kappa))$ for all $k\ge 1$ and $d\ge 2$ remains an
open problem.

\subsection{Dyadic capping, ordered-tree merge joins, and multi-block curved chaining}\label{sec:bound-cap}

Finally, the dyadically capped schedule $H_{K,r}$ in~\eqref{eq:capped-def}
connects directly to the ordered-tree cost and order-information structures
studied in~\cite{L3,L4}, while highlighting a boundary between Euclidean and
curved multi-block guarantees. In~\cite{L3}, pricing merge ties at relative
weight $2^s-1$ on an ordered binary tree induces the scale join
\[
  J_s(X,Y) \;=\; \frac{X+Y+\sqrt{(X+Y)^2+4(2^s-1)XY}}{2},
\]
which yields the Silver join $J_1(X,X)=\rho X$ at unit price $s=1$ and collapses
to the tie-free additive join $J_0(X,Y)=X+Y$ as $s\downarrow 0$. Accordingly,
$H_{K,r}$ applies $J_1$ on the bottom $r$ levels of the complete binary tree and
switches to $J_0$ on the top $K-r$ levels; equivalently, in the decomposition
of~\cite{L4} into $2^{K-r}$ blocks $H_r$ separated by markers
$c_i=1+\rho^r\rho^{v_2(i)-1}$, replacing those markers by unit steps in
Euclidean space sacrifices $(\rho/2)^{K-r}$ relative to $H_K$ while achieving
the global worst-case rate $(2\cdot 2^{K-r}\rho^r-1)^{-1}$ of
Theorem~\ref{thm:accel}(i). On a curved manifold or under a finite-order
retraction, large steps above level $r$ drive the rapid growth of the
fixed-level Taylor coefficients in Theorem~\ref{thm:rg}, and
Theorem~\ref{thm:accel}(i) certifies a single block $H_r$ once
$C_2\rho^{3r}\delta_{\mathrm{geom}}(\Delta_0)\le 1$. However, unlike the
strongly convex restarted regime of Theorem~\ref{thm:accel}(ii)---where each
epoch contracts distance to $x_\star$ by $1/2$ inside
$B_M(x_\star,R_{\mathrm{acc}})$---chaining $2^{K-r}$ blocks into $H_{K,r}$ for
general non-strongly-convex ($\mu=0$) objectives on $(M,g)$ remains open,
because the perturbed certificate slack in~\eqref{eq:curved-mu0} does not
telescope across arbitrarily many additive joins without iterate contraction.

\appendix

\section{Stiefel Connections and Retraction Aberration Proofs}\label{app:stiefel}

\subsection{Proof of Lemma~\ref{lem:stiefel-acc} (Stiefel covariant accelerations)}\label{app:stiefel-acc}

Let $\gamma\colon(-\varepsilon,\varepsilon)\to\St(m,r)$ be smooth with
$\gamma(0)=X$ and $\dot\gamma(0)=V\in T_X\St(m,r)$. Under $g_{\mathrm{E}}$,
$\St(m,r)\subset\R^{m\times r}$ is an embedded Riemannian submanifold whose
normal space at $X$ is $\{X S:S=S^\top\in\R^{r\times r}\}$ (since
$\tr((XS)^\top(XA+B))=\tr(SA)=0$ for all skew $A$ and $X^\top B=0$). By Gauss's
submanifold formula, $\nabla^{\mathrm{E}}_{\dot\gamma}\dot\gamma(0)$ is the
$g_{\mathrm{E}}$-orthogonal projection $P_{T_X}(\ddot\gamma(0))
=\ddot\gamma(0)-X\sym(X^\top\ddot\gamma(0))$, proving~\eqref{eq:acc-euc}.

For the canonical metric $g_{\mathrm{c}}$ in~\eqref{eq:stiefel-metrics}, put
$G_X:=I_m-\frac{1}{2}XX^\top$, so $\ip{U}{W}_{\mathrm{c}}=\tr(U^\top G_X W)$.
Because $\gamma^\top\dot\gamma=-\dot\gamma^\top\gamma$ is skew-symmetric along
$\gamma(t)\in\St(m,r)$, the canonical kinetic energy Lagrangian reads
\[
  \mathcal L(\gamma,\dot\gamma)
  \;=\; \frac{1}{2}\tr\big(\dot\gamma^\top G_\gamma\dot\gamma\big)
  \;=\; \frac{1}{2}\tr(\dot\gamma^\top\dot\gamma)
        + \frac{1}{4}\tr\!\big((\gamma^\top\dot\gamma)^2\big).
\]
Let $\gamma_s(t)\in\St(m,r)$ be a smooth variation with $\gamma_0=\gamma$ and
compactly supported variation field
$W(t)=\partial_s\gamma_s(t)|_{s=0}\in T_{\gamma(t)}\St(m,r)$. Varying
$\frac{1}{4}\int\tr((\gamma^\top\dot\gamma)^2)\,dt$ gives
$\frac{1}{2}\int\tr((\gamma^\top\dot\gamma)(W^\top\dot\gamma+\gamma^\top\dot W))\,dt$;
since $(\gamma^\top\dot\gamma)^\top=-\gamma^\top\dot\gamma$, we have
$\tr((\gamma^\top\dot\gamma)\gamma^\top\dot W)=-\tr(\dot W^\top\gamma(\gamma^\top\dot\gamma))$,
which integrates by parts to $+\tr(W^\top\frac{d}{dt}[\gamma(\gamma^\top\dot\gamma)])$.
Evaluating the full Euler--Lagrange first variation at $t=0$ ($\gamma(0)=X$,
$\dot\gamma(0)=V$, $X^\top V=-V^\top X$) yields
\[
  \ip{\nabla^{\mathrm{c}}_{\dot\gamma}\dot\gamma(0)}{W(0)}_{\mathrm{c}}
  \;=\; \tr\!\left(W(0)^\top\left[G_X\ddot\gamma(0) + V V^\top X
        - \frac{1}{2}X V^\top V\right]\right).
\]
Now set $Z:=\ddot\gamma(0)+V V^\top X+X((X^\top V)^2+V^\top V)$. Differentiating
$\gamma^\top\gamma=I_r$ twice at $t=0$ gives $\sym(X^\top\ddot\gamma(0))=-V^\top V$;
since $X^\top V V^\top X=-(X^\top V)^2$ is symmetric,
\[
  \sym(X^\top Z)
  \;=\; -V^\top V - (X^\top V)^2 + (X^\top V)^2 + V^\top V
  \;=\; 0,
\]
so $Z\in T_X\St(m,r)$. Multiplying by $G_X$ ($G_X X=\frac{1}{2}X$) gives
\[
  G_X Z \;=\; G_X\ddot\gamma(0) + V V^\top X
              + \frac{1}{2}X\big(2(X^\top V)^2 + V^\top V\big).
\]
Because every $W\in T_X\St(m,r)$ has $W^\top X$ skew-symmetric, $\tr(W^\top X S)=0$
for every symmetric $S\in\R^{r\times r}$. Thus
$\ip{Z}{W}_{\mathrm{c}}=\tr(W^\top G_X Z)
=\ip{\nabla^{\mathrm{c}}_{\dot\gamma}\dot\gamma(0)}{W}_{\mathrm{c}}$ holds for
every $W\in T_X\St(m,r)$, proving $Z=\nabla^{\mathrm{c}}_{\dot\gamma}\dot\gamma(0)$
and establishing~\eqref{eq:acc-can}~\cite[Eq.~(2.22)]{EAS}.

\subsection{Proof of Proposition~\ref{prop:stiefel} (QR and Polar aberrations)}\label{app:stiefel-prop}

Write $\gamma(t)=\Retr_X(tV)$ with $\gamma(0)=X$ and $\dot\gamma(0)=V\in T_X\St(m,r)$.
For $\Retr^{\mathrm{QR}}$, factor $X+tV=Q(t)R(t)$ with $Q(t)\in\St(m,r)$ and
upper-triangular $R(t)=I_r+t R_1+\frac{1}{2}t^2 R_2+O(t^3)$ having positive
diagonal. Since $X^\top V+V^\top X=0$, we have
$R(t)^\top R(t)=(X+tV)^\top(X+tV)=I_r+t^2 V^\top V$. Matching order $t$ gives
$R_1^\top+R_1=0$; as $R_1$ is upper-triangular with real diagonal, $R_1=0$.
Matching order $t^2$ gives $R_2^\top+R_2=2V^\top V$, whose unique
upper-triangular solution is $R_2=V^\top V-\skewtri(V^\top V)$ (diagonal
$\diag(V^\top V)$ and strict upper triangle $2(V^\top V)_{ij}$ for $i<j$).
Expanding $Q(t)=(X+tV)R(t)^{-1}=X+tV-\frac{1}{2}t^2 X R_2+O(t^3)$ gives
$\ddot Q(0)=-X(V^\top V)+X\skewtri(V^\top V)$. Applying $P_{T_X}$
in~\eqref{eq:acc-euc} kills $-X(V^\top V)$ and preserves $X\skewtri(V^\top V)$.
For $\Retr^{\mathrm{Pol}}$, $(I_r+t^2 V^\top V)^{-1/2}=I_r-\frac{1}{2}t^2 V^\top V+O(t^4)$
gives $\ddot\gamma_{\mathrm{Pol}}(0)=-X(V^\top V)$, whose $P_{T_X}$-projection
is zero. This proves~\eqref{eq:stiefel-euc}.

For the dimension conditions in~(i), if $r=1$ then $\skewtri$ acts on $\R^{1\times 1}$
and vanishes; if $m=r=2$, every $V=XA$ has $2\times 2$ skew $A$, so $V^\top V=A^\top A$
is scalar-diagonal and $\skewtri(V^\top V)=0$. Conversely, if $2\le r<m$,
choosing $V=e_{r+1}(e_1+e_2)^\top$ gives $(V^\top V)_{21}=1\ne 0$; if $m=r\ge 3$,
choosing $V=XA$ with $A=e_1e_2^\top-e_2e_1^\top+e_1e_3^\top-e_3e_1^\top$ gives
$(V^\top V)_{32}=(A^\top A)_{32}=1\ne 0$. On $\Sph^{m-1}$ ($r=1$), for unit $x$
and $v\perp x$,
\[
  \Log_x\!\left(\frac{x+tv}{\sqrt{1+t^2\sq{v}}}\right)
  \;=\; \frac{\arctan(t\norm{v})}{\norm{v}}\,v
  \;=\; tv - \frac{1}{3}t^3\sq{v}v + O(t^5),
\]
giving $\mathfrak{a}_3(x)[v,v,v]=-2\sq{v}v$.

For~(ii), decompose $V=XA+B$ with $A=X^\top V=-A^\top$ and $B=(I_m-XX^\top)V$.
Since $\sym(X^\top\ddot\gamma(0))=-V^\top V$, we have
$\ddot\gamma(0)=P_{T_X}(\ddot\gamma(0))-X(V^\top V)$. Substituting this and
$VV^\top X=(XA+B)(-AX)=-XA^2-BA$ into~\eqref{eq:acc-can} cancels $-X(V^\top V)$
and $-XA^2=-X(X^\top V)^2$, yielding
\[
  \nabla^{\mathrm{c}}_{\dot\gamma}\dot\gamma(0)
  \;=\; P_{T_X}\!\big(\ddot\gamma(0)\big) - BA
  \;=\; \nabla^{\mathrm{E}}_{\dot\gamma}\dot\gamma(0) - (I_m-XX^\top)V(X^\top V).
\]
Combining with~\eqref{eq:stiefel-euc} gives~\eqref{eq:stiefel-can}--\eqref{eq:polar-can},
and Example~\ref{ex:stiefel-metrics} exhibits $BA\ne 0$ for all $1<r<m$.

\section{Closed-Form \texorpdfstring{$\Q(\sqrt{2})$}{Q(sqrt(2))} Coefficient Algebra for Theorem~\ref{thm:rg}}\label{app:jet-algebra}

We verify the closed-form solutions~\eqref{eq:ck-closed}--\eqref{eq:alpha2}
and~\eqref{eq:dk-closed}--\eqref{eq:alpha3} of the recurrences~\eqref{eq:ck-rec}
and~\eqref{eq:dk-rec} using $\rho=1+\sqrt{2}$, $\rho^{-1}=\sqrt{2}-1$,
$\rho^2=2\rho+1$, $\rho^3=5\sqrt{2}+7$, and $\rho^{-3}=5\sqrt{2}-7$.

\para{1. Quadratic recurrence~\eqref{eq:ck-rec}}
Here $\mu_2=\rho^{-1}+\rho^{-2}=2-\sqrt{2}$. At $k=1$, substituting
$\beta_2=\frac{4\sqrt{2}}{3}$ and $\gamma_3=1+\frac{2\sqrt{2}}{3}=\rho^2/3$
into~\eqref{eq:ck-closed} gives
\begin{align*}
  &\frac{4\sqrt{2}}{3}(2-\sqrt{2}) + (\sqrt{2}-1) + 2(3-2\sqrt{2})
   + \frac{3+2\sqrt{2}}{3}(5\sqrt{2}-7)\\
  &\qquad =\; \frac{8\sqrt{2}-8}{3} + (5-3\sqrt{2}) + \frac{\sqrt{2}-1}{3}
   \;=\; 2 \;=\; c_1.
\end{align*}
For $k\ge 2$, substituting the ansatz
$c_{k-1}=\beta_2\mu_2^{k-1}+\rho^{-(k-1)}+2\rho^{-2(k-1)}+\gamma_3\rho^{-3(k-1)}$
into $c_k=\mu_2 c_{k-1}-\rho^{-k-1}-2\rho^{-2k+1}-\rho^{-3k+3}$ preserves
$\beta_2\mu_2^k$ and maps the coefficients of $\rho^{-k}$, $\rho^{-2k}$, and
$\rho^{-3k}$ respectively to
\[
  \mu_2\rho - \rho^{-1} \;=\; (1+\rho^{-1})-\rho^{-1} \;=\; 1,
  \qquad
  2\mu_2\rho^2 - 2\rho \;=\; 2(\rho+1)-2\rho \;=\; 2,
\]
and $\gamma_3\mu_2\rho^3-\rho^3=\gamma_3(\rho^2+\rho)-\rho^3
=\gamma_3(3\rho+1)-3\rho\gamma_3=\gamma_3$ (since $\gamma_3=\rho^2/3$ implies
$3\rho\gamma_3=\rho^3$). This proves~\eqref{eq:ck-closed}. Since
$\rho^{k-2}\mu_2^{k-1}=\rho^{-1}(\rho\mu_2)^{k-1}=(\rho^{-1}/\sqrt{2})2^{k/2}$,
we obtain $m_k^{(2)}/2^{k/2}\to -(\rho^{-1}/\sqrt{2})\beta_2=-\frac{4(\sqrt{2}-1)}{3}=-\alpha_2$,
proving~\eqref{eq:alpha2}.

\para{2. Cubic recurrence~\eqref{eq:dk-rec}}
Here $\mu_3=\rho^{-1}+\rho^{-3}=6\sqrt{2}-8$, and expanding the inhomogeneous
term in~\eqref{eq:dk-rec} gives
\[
  \rho^{-(k-1)}\big(\rho^{-1}+\rho^{-(k-1)}\big)^3
  \;=\; \rho^{-2}\cdot\rho^{-k} + 3\cdot\rho^{-2k}
        + 3\rho^2\cdot\rho^{-3k} + \rho^4\cdot\rho^{-4k}.
\]
Seeking $d_k=\beta_3\mu_3^k+\sum_{j=1}^4\delta_j\rho^{-jk}$ requires
$(\mu_3\rho^j-1)\delta_j=-\text{inhom}_j$ for $j=1,2,3,4$:
\begin{itemize}
\setlength{\itemsep}{2pt}
\item $j=1$: $\mu_3\rho-1=(1+\rho^{-2})-1=\rho^{-2}$, so $\delta_1=-\rho^{-2}/\rho^{-2}=-1$.
\item $j=2$: $\mu_3\rho^2-1=\rho+\rho^{-1}-1=2\sqrt{2}-1$, so
$\delta_2=-3/(2\sqrt{2}-1)=-3(2\sqrt{2}+1)/7=-\frac{3+6\sqrt{2}}{7}$.
\item $j=3$: $\mu_3\rho^3-1=\rho^2+1-1=\rho^2$, so $\delta_3=-3\rho^2/\rho^2=-3$.
\item $j=4$: $\mu_3\rho^4-1=\rho^3+\rho-1=(7+5\sqrt{2})+\sqrt{2}=7+6\sqrt{2}$
(norm $49-72=-23$), so $\delta_4=-\rho^4/(7+6\sqrt{2})
=-(17+12\sqrt{2})(6\sqrt{2}-7)/23=-\frac{25+18\sqrt{2}}{23}$.
\end{itemize}
Matching $d_1=2\sqrt{2}$ determines $\beta_3=(2\sqrt{2}-\sum_{j=1}^4\delta_j\rho^{-j})/\mu_3$:
summing $\sum_{j=1}^4\delta_j\rho^{-j}$ over common denominator $161=7\times 23$
and dividing by $6\sqrt{2}-8$ (norm $64-72=-8$) yields
$\beta_3=\frac{888+264\sqrt{2}}{161}$, proving~\eqref{eq:dk-closed}. Finally,
since $\rho\mu_3=1+\rho^{-2}=4-2\sqrt{2}=2^{3/2}\rho^{-1}$, we have
$m_k^{(3)}/(4-2\sqrt{2})^k\to -(\rho^{-1}/(4-2\sqrt{2}))\beta_3
=-\frac{132+222\sqrt{2}}{161}=-\alpha_3$, proving~\eqref{eq:alpha3}.

\section{Explicit Constants in Triangle Holonomy and Perturbed Join Certificates}\label{app:constants}

\subsection{Proof of Lemma~\ref{lem:holonomy} (Triangle holonomy linearization)}\label{app:holonomy-proof}

For any $z=\exp_{x_\star}(u)\in B_M(x_\star,2R)$, define the linear map
$E_u:=\Gamma_{z\to x_\star}\circ d(\exp_{x_\star})_u\colon T_{x_\star}M\to T_{x_\star}M$.
Along the unit-speed radial geodesic $\tau\mapsto\exp_{x_\star}(\tau u/\norm{u})$
($0\le\tau\le r:=\norm{u}$), any normal Jacobi field $J$ with $J(0)=0$ and
$\norm{J'(0)}=1$ satisfies $\norm{J(\tau)}\le\kappa^{-1/2}\sinh(\sqrt{\kappa}\,\tau)$
by Lemma~\ref{lem:rauch-berger}(i). Integrating the parallel-transported Jacobi
equation $\tilde J''(\tau)+\tilde R(\tau)\tilde J(\tau)=0$ twice gives
\[
  \opnorm{E_u - I}
  \;\le\; \frac{1}{r}\int_0^r (r-\tau)\kappa\frac{\sinh(\sqrt{\kappa}\,\tau)}{\sqrt{\kappa}}\,d\tau
  \;=\; \frac{\sinh(\sqrt{\kappa}\,r)}{\sqrt{\kappa}\,r} - 1
  \;\le\; \frac{1}{5}\kappa\sq{u}
\]
whenever $\sqrt{\kappa}\norm{u}\le 3/4$ (since $(\sinh\xi)/\xi-1\le\xi^2/5$ on
$[0,3/4]$, where $\frac{1}{5}(3/4)^2=9/80$). Hence $\opnorm{E_u}\le 89/80$ and
$\opnorm{E_u^{-1}-I}\le\frac{\kappa\sq{u}/5}{1-9/80}\le\frac{1}{4}\kappa\sq{u}$
(so $\opnorm{E_u^{-1}}=\opnorm{d(\Log_{x_\star})_z}\le 80/71<5/4$).

Now set $\eta(s):=\exp_x(sv)$ and $u(s):=\Log_{x_\star}(\eta(s))$ for
$s\in[0,1]$, so $\norm{u(s)}\le\norm{y}+s\norm{v}\le 3/(4\sqrt{\kappa})$ and
$\dot u(s)=E_{u(s)}^{-1}(\Gamma_{\eta(s)\to x_\star}\dot\eta(s))$. Because
$\dot\eta(s)=\Gamma_{x\to\eta(s)}v$, the parallel-transported velocity
$w(s):=\Gamma_{\eta(s)\to x_\star}\dot\eta(s)=H_\triangle(s)w_0$ differs from
$w_0:=\Gamma_{x\to x_\star}v$ by holonomy $H_\triangle(s)$ around the geodesic
triangle $(x_\star,x,\eta(s))$, spanned by the ruled surface
$\Sigma(\tau,\sigma):=\exp_{x_\star}(\tau u(\sigma))$ ($0\le\tau\le 1$,
$0\le\sigma\le s$). Applying Berger's inequality (Lemma~\ref{lem:rauch-berger}(ii))
with area element $\norm{\partial_\tau\Sigma\wedge\partial_\sigma\Sigma}\le\norm{u(\sigma)}
\opnorm{E_{\tau u(\sigma)}}\norm{\dot u(\sigma)}$ and integrating the
Ambrose--Singer holonomy derivative over $[0,1]\times[0,s]$ yields
\[
  \opnorm{H_\triangle(s)-I}
  \;\le\; \frac{4}{3}\kappa\int_0^s \norm{u(\sigma)}
          \left(\int_0^1 \tau\frac{89}{80}\,d\tau\right)\frac{80}{71}\norm{v}\,d\sigma
  \;\le\; \frac{6}{7}\kappa\int_0^s \big(\norm{y}+\sigma\norm{v}\big)\norm{v}\,d\sigma.
\]
Writing $\dot u(s)-w_0=E_{u(s)}^{-1}(H_\triangle(s)-I)w_0+(E_{u(s)}^{-1}-I)w_0$
and integrating $s\in[0,1]$ gives
\begin{align*}
  \norm{u(1)-y-w_0}
  &\;\le\; \left[\frac{80}{71}\cdot\frac{6}{7}\left(\frac{1}{2}\norm{y}\norm{v}+\frac{1}{6}\sq{v}\right)
           +\frac{1}{4}\left(\sq{y}+\norm{y}\norm{v}+\frac{1}{3}\sq{v}\right)\right]\kappa\norm{v}\\
  &\;\le\; \frac{3}{4}\kappa\big(\norm{y}+\norm{v}\big)^2\norm{v},
\end{align*}
proving~\eqref{eq:holonomy}.

\subsection{Perturbed balanced join slack in Theorem~\ref{thm:accel}(i)}\label{app:join-slack}

In the proof of~\eqref{eq:curved-mu0} ($L=1$), for any visited points $x_a,x_b$
with $\norm{y_a},\norm{y_b}\le\frac{3}{2}\Delta_0$, setting
$\xi_{a,b}=\Gamma_{x_\star\to x_a}(g_b-g_a)$ ($\norm{\xi_{a,b}}\le 3\Delta_0$)
and $w_{a,b}=\exp_{x_a}(\xi_{a,b})$ gives $f(w_{a,b})-f(x_\star)\le F_a+\frac{1}{2}\sq{g_b}$
by geodesic $1$-smoothness from $x_a$ and
$f(w_{a,b})-f(x_\star)\ge F_b+\frac{1}{2}\sq{g_b}+\ip{g_b}{\Gamma_{x_b\to x_\star}\Log_{x_b}(w_{a,b})}$
by geodesic convexity from $x_b$. Applying Lemma~\ref{lem:holonomy} first to
$(x_a,\xi_{a,b})$ ($\Log_{x_\star}(w_{a,b})=y_a+(g_b-g_a)+O(\kappa\Delta_0^3)$)
and then to $(x_b,\Log_{x_b}(w_{a,b}))$ gives
$\norm{\Gamma_{x_b\to x_\star}\Log_{x_b}(w_{a,b})-(u_a-u_b)}\lesssim\kappa\Delta_0^3$,
whence $B_{\mathrm{Euc}}(a,b):=F_a-F_b-\ip{g_b}{u_a-u_b}\ge -C'\kappa\Delta_0^4$.

At each balanced Silver join $H_k=(H_{k-1},1+b,H_{k-1})$ ($1\le k\le r$,
$X=\rho^{k-1}$, $b=\rho^{k-2}$, $W=\rho^k$), put $\bar m^+:=u_m-b g_m$ and let
$m^+=\Log_{x_\star}(\Retr_{x_m}(-(1+b)\grad f(x_m)))$ be the true normal-coordinate
midpoint. Substituting $C_X(\bar m^+,q;\zeta)=C_X(m^+,q;\zeta)+(\sq{\bar m^+-u_\zeta}-\sq{m^+-u_\zeta})$
for $\zeta\in\{z,m,q\}$ into~\eqref{eq:join-id} yields
\begin{align*}
  C_W(s_0,q;z)
  &\;=\; C_X(s_0,m;z)+C_X(m^+,q;z)+2b\,B_{\mathrm{Euc}}(z,m)\\
  &\quad +\rho\Big(C_X(m^+,q;m)+C_X(m^+,q;q)+2b\,B_{\mathrm{Euc}}(q,m)\Big)
         + \mathcal R_{\mathrm{mid}}(z),
\end{align*}
where $|\mathcal R_{\mathrm{mid}}(z)|\le(1+2\rho)\norm{m^+-\bar m^+}\max_{\zeta\in\{z,m,q\}}\norm{m^++\bar m^+-2u_\zeta}$.
Whenever $C_{X}\ge -\eta_{k-1}$ holds on $H_{k-1}$ with $\eta_{k-1}\le\frac{1}{4}\Delta_0^2$,
testing at $z=\star$ bounds $\sq{u_m}+X^2\sq{g_m}\le\sq{y_{\mathrm{in}}}+\eta_{k-1}+2X C'\kappa\Delta_0^4$,
which pre-damps $(1+b)\norm{g_m}\le 3\Delta_0$ and ensures via~\eqref{eq:retr-nonasymp}
and Lemma~\ref{lem:holonomy} that $\norm{m^+-\bar m^+}\lesssim\Delta_0\delta_{\mathrm{geom}}(\Delta_0)$
and $|\mathcal R_{\mathrm{mid}}(z)|\lesssim\Delta_0^2\delta_{\mathrm{geom}}(\Delta_0)$
for $\norm{u_z}\le 3\Delta_0$. Consequently, the certificate slack obeys
\[
  \eta_k
  \;\le\; (2+2\rho)\eta_{k-1} + C''\rho^{k-1}\kappa\Delta_0^4
          + C''\Delta_0^2\,\delta_{\mathrm{geom}}(\Delta_0)
  \qquad \big(2+2\rho=4+2\sqrt{2}<\rho^3\big),
\]
giving $\eta_k\lesssim\rho^{3k}\Delta_0^2\delta_{\mathrm{geom}}(\Delta_0)$ for
$1\le k\le r$. Under $C_2\rho^{3r}\delta_{\mathrm{geom}}(\Delta_0)\le 1$,
prefix telescoping keeps $\norm{y_t}\le\frac{3}{2}\Delta_0<2\Delta_0$, and
evaluating~\eqref{eq:sq-comp} at $W=\rho^r$:
\[
  \Delta_0^2-(4\rho^r-2)\big(f(x_{n_r})-f(x_\star)\big)
  \;\ge\; C_{\rho^r}(y_0,y_{n_r};\star)+2(\rho^r-1)B_{\mathrm{Euc}}(\star,n_r)
  \;\ge\; -\eta_r-2\rho^r C'\kappa\Delta_0^4
\]
divides by $2(2\rho^r-1)$ to establish~\eqref{eq:curved-mu0}.

\phantomsection
\addcontentsline{toc}{section}{References}
\markboth{References}{References}
\begingroup
\small
\begin{thebibliography}{PRSB}
\setlength{\itemsep}{2pt plus 1pt minus 1pt}
\raggedright

\bibitem[AMS]{AMS} P.-A. Absil, R. Mahony and R. Sepulchre,
\emph{Optimization Algorithms on Matrix Manifolds}, Princeton University Press,
2008.

\bibitem[AM]{AM} P.-A. Absil and J. Malick,
\emph{Projection-like retractions on matrix manifolds}, SIAM J. Optim.\
\textbf{22} (2012), 135--158.

\bibitem[AS]{AS} K. Ahn and S. Sra,
\emph{From Nesterov's estimate sequence to Riemannian acceleration}, Proc.\ 33rd
Conf.\ Learning Theory (COLT), PMLR \textbf{125} (2020), 84--118,
\arx{2001.08876}.

\bibitem[AP1]{AP1} J.~M. Altschuler and P.~A. Parrilo,
\emph{Acceleration by stepsize hedging: Multi-step descent and the Silver
stepsize schedule}, J. ACM \textbf{72} (2025), Art.~9, 1--38, \arx{2309.07879}.

\bibitem[AP2]{AP2} J.~M. Altschuler and P.~A. Parrilo,
\emph{Acceleration by stepsize hedging II: Silver stepsize schedule for smooth
convex optimization}, Math.\ Program.\ (2024), \arx{2309.16530}.

\bibitem[Bou]{Bou} N. Boumal,
\emph{An Introduction to Optimization on Smooth Manifolds}, Cambridge University
Press, 2023.

\bibitem[CE]{CE} J. Cheeger and D.~G. Ebin,
\emph{Comparison Theorems in Riemannian Geometry}, North-Holland, 1975;
reprinted AMS Chelsea Publishing, 2008.

\bibitem[Cri]{Cri} C. Criscitiello,
\emph{Tight lower bounds for Lipschitz geodesically convex optimization on
hyperbolic space}, \arx{2610.26815}.

\bibitem[CB1]{CB1} C. Criscitiello and N. Boumal,
\emph{Negative curvature obstructs acceleration for strongly geodesically convex
optimization, even with exact first-order oracles}, Proc.\ 35th Conf.\ Learning
Theory (COLT), PMLR \textbf{178} (2022), 496--542, \arx{2111.13263}.

\bibitem[CB2]{CB2} C. Criscitiello and N. Boumal,
\emph{Curvature and complexity: Better lower bounds for geodesically convex
optimization}, Proc.\ 36th Conf.\ Learning Theory (COLT), PMLR \textbf{195}
(2023), 2969--3013, \arx{2306.02959}.

\bibitem[CK]{CK} C. Criscitiello and J. Kim,
\emph{Horospherically convex optimization on Hadamard manifolds, Part I},
\arx{2505.16970}.

\bibitem[EAS]{EAS} A. Edelman, T.~A. Arias and S.~T. Smith,
\emph{The geometry of algorithms with orthogonality constraints}, SIAM J. Matrix
Anal.\ Appl.\ \textbf{20} (1998), 303--353.

\bibitem[GSW]{GSW} B. Grimmer, K. Shu and A.~L. Wang,
\emph{Composing optimized stepsize schedules for gradient descent},
\arx{2410.16249}.

\bibitem[HM]{HM} L. Hamilton and A. Moitra,
\emph{A no-go theorem for robust acceleration in the hyperbolic plane}, Adv.\
Neural Inf.\ Process.\ Syst.\ (NeurIPS) \textbf{34} (2021), 2893--2904,
\arx{2101.05657}.

\bibitem[JH]{JH} Y. Jeong and Y. Hong,
\emph{Silver rate is sharp for gradient descent}, \arx{2611.30100v2}.

\bibitem[Kaul]{Kaul} H. Kaul,
\emph{Schranken f\"ur die Christoffelsymbole}, Manuscripta Math.\ \textbf{19}
(1976), 173--183.

\bibitem[KY]{KY} J. Kim and I. Yang,
\emph{Accelerated gradient methods for geodesically convex optimization:
Tractable algorithms and convergence analysis}, Proc.\ 39th Int.\ Conf.\ Machine
Learning (ICML), PMLR \textbf{162} (2022), 11255--11282, \arx{2202.02036}.

\bibitem[L1]{L1} X. Li,
\emph{Entropy rigidity at the Silver rate of gradient descent: A perspective
from arithmetic tensor geometry}, \hex{2612.03862v1}, 2026.

\bibitem[L2]{L2} X. Li,
\emph{The geometry of step sizes at the Silver rate: R\'enyi entropy, Hausdorff
limits, and arithmetic tensor costs}, \hex{2612.04030v1}, 2026.

\bibitem[L3]{L3} X. Li,
\emph{Arithmetic tensor costs of ordered binary trees}, preprint, 2026.

\bibitem[L4]{L4} X. Li,
\emph{The information cost of order in gradient descent}, preprint, 2026.

\bibitem[MRP]{MRP} D. Mart\'inez-Rubio, C. Roux and S. Pokutta,
\emph{Convergence and trade-offs in Riemannian gradient descent and Riemannian
proximal point}, Proc.\ 41st Int.\ Conf.\ Machine Learning (ICML), 2024,
\arx{2403.10429}.

\bibitem[Nes]{Nes} Y. Nesterov,
\emph{Lectures on Convex Optimization}, 2nd ed., Springer, 2018.

\bibitem[PRSB]{PRSB} J. Park, A. Roy, J.~W. Siegel and A. Bhattacharya,
\emph{Acceleration via silver step-size on Riemannian manifolds with
applications to Wasserstein space}, Adv.\ Neural Inf.\ Process.\ Syst.\
(NeurIPS) \textbf{38} (2025), \arx{2506.06160}.

\bibitem[Udr]{Udr} C. Udri\c{s}te,
\emph{Convex Functions and Optimization Methods on Riemannian Manifolds},
Kluwer Academic Publishers, 1994.

\bibitem[YL]{YL} Y. Ye and K. Liu,
\emph{Silver rate is (almost) optimal for gradient descent}, \arx{2609.09152v3}.

\bibitem[ZS1]{ZS1} H. Zhang and S. Sra,
\emph{First-order methods for geodesically convex optimization}, Proc.\ 29th
Conf.\ Learning Theory (COLT), PMLR \textbf{49} (2016), 1617--1638,
\arx{1602.06053}.

\bibitem[ZS2]{ZS2} H. Zhang and S. Sra,
\emph{An estimate sequence for geodesically convex optimization}, Proc.\ 31st
Conf.\ Learning Theory (COLT), PMLR \textbf{75} (2018), 1703--1723,
\arx{1806.02812}.

\end{thebibliography}
\endgroup
\end{document}